\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{newpxtext,amsmath,amssymb,amsthm,mathtools,newpxmath}
\usepackage{microtype}
\usepackage[textwidth=156mm,textheight=244mm,top=26mm,headheight=16pt,headsep=13pt]{geometry}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{fancyhdr}
\definecolor{deep}{HTML}{164762}
\definecolor{sea}{HTML}{086561}
\definecolor{fire}{HTML}{A44720}
\definecolor{slate}{HTML}{44505A}
\definecolor{mist}{HTML}{CED6D9}
\usepackage[colorlinks,linkcolor=deep,urlcolor=deep,citecolor=deep,
  bookmarksnumbered,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The diameter and mean distance of the burnt pancake graph},
  pdfauthor={Yunpeng Li},
  pdfsubject={Signed permutations and prefix reversals},
  pdfkeywords={burnt pancake graph, signed prefix reversal, diameter, sorting}}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{example}{Example}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\rev}[1]{\overline{#1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\papertitle}{The diameter and mean distance of the burnt pancake graph}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{\papertitle}{title}
\begin{center}
  {\fontsize{21}{25}\selectfont\bfseries The diameter and mean distance\\
   of the burnt pancake graph\par}
  \vspace{6pt}
  {\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
   \large Yunpeng Li\footnote{The Chinese University of Hong Kong, Shenzhen.
   Email \href{mailto:liyunpeng@cuhk.edu.cn}{\texttt{liyunpeng@cuhk.edu.cn}}.}\par}
\end{center}
\setcounter{footnote}{0}

\begin{abstract}
A burnt pancake flip reverses a prefix of a signed permutation and
changes the sign of each entry in that prefix. We prove that the
diameter of the burnt pancake graph is \(3n/2+O(n/\log n)\).
We give a counting proof of Cibulka's lower bound \(\lceil 3n/2\rceil+1\) for the negative
identity when \(n\ge2\) and extend it to \(J_n=(1,-2,\ldots,-n)\)
when \(n\ge3\). We also prove that the mean distance is
\(n+(1+o(1))n/\log_2 n\), settling a conjecture of Cibulka and
determining the coefficient of the second term.
For the diameter we adapt the two-sided construction of Qin, Sun
and Wang to prescribed signs. When the signs prevent a pair of flips
from creating a desired adjacency on one side, we use these
constraints to form chains of cuts and plan flips on the other side.
Both upper bounds use block rearrangements to change the distribution
of a signed permutation at low expected cost.
\end{abstract}

\section{Introduction}\label{sec:intro}

Read a stack of \(n\) pancakes from top to bottom as a signed
permutation \(w=(w_1,\ldots,w_n)\). The absolute values are the labels
\(1,\ldots,n\), each used once. The signs record which faces are up.
A \emph{flip} \(f_k\) turns over the top \(k\) pancakes,
\[
       f_k(w)=(-w_k,\ldots,-w_1,w_{k+1},\ldots,w_n)
       \qquad(1\le k\le n).
\]
The burnt pancake graph has these stacks as vertices and flips as
edges. Write \(d(P,Q)\) for the fewest flips taking \(P\) to \(Q\).
By relabelling the pancakes and choosing a reference face for each,
we can send any target \(Q\) to \(I_n=(1,\ldots,n)\). This operation
commutes with flips. Thus the diameter is
\[
                    G(n)=\max_{P,Q}d(P,Q)=\max_P d(P,I_n).
\]

\begin{theorem}\label{thm:main}
The diameter of the burnt pancake graph satisfies
\begin{equation}\label{eq:main}
     G(n)=\frac{3n}{2}+O\!\left(\frac{n}{\log n}\right).
\end{equation}
A randomized algorithm achieves the upper bound in expected polynomial
time. The two stacks \(-I_n=(-1,-2,\ldots,-n)\) and \(J_n=(1,-2,\ldots,-n)\)
satisfy
\[
\begin{aligned}
       d(-I_n,I_n)&\ge \lceil 3n/2\rceil+1 &&(n\ge2),\\
       d(J_n,I_n)&\ge \lceil 3n/2\rceil+1 &&(n\ge3).
\end{aligned}
\]
\end{theorem}

Gates and Papadimitriou~\cite{GP} introduced the problem and proved
\(3n/2-1\le G(n)\le 2n+3\). Cohen and Blum~\cite{CB} improved the
bounds to \(3n/2\) and \(2n-2\), the latter for \(n\ge10\).
Cibulka~\cite{C} proved the stated bound for \(-I_n\) and reported
\(G(n)\le 2n-6\) for \(n\ge16\).

Several constructions sort \(-I_n\)~\cite{HS,P,JO}. The two stacks
in Theorem~\ref{thm:main} can lie at different distances from \(I_n\). Cohen and
Blum~\cite{CB} computed \(d(-I_{15},I_{15})=24\), whereas
Cibulka~\cite[Section~6]{C} found \(d(J_{15},I_{15})=G(15)=25\).

Appendix~\ref{app:lower} proves both lower bounds by tracking the
neighbors of each pancake. For even \(n\ge4\), Corollary~\ref{cor:even}
characterizes equality for \(J_n\) in terms of a sorting sequence
for \(J_{n-1}\).

Our upper bound applies to every signed stack. In particular,
\(\lim_{n\to\infty}G(n)/n=3/2\). Whether \(G(n)-3n/2\) stays bounded
remains open. The algorithm uses very large size thresholds and is
of theoretical interest. Throughout, \(\log\) denotes the natural logarithm.

\subsection{Mean distance}

Let \(W_n=(W_{n,1},\ldots,W_{n,n})\) be a uniformly random signed
permutation of length \(n\).
By the relabelling symmetry, \(D_n=d(W_n,I_n)\) also has the
distribution of the distance between two independent uniform vertices.
Cibulka~\cite[Theorems 5 and 6]{C} obtained a lower bound of
\(n+\Omega(n/\log n)\) on the mean and an algorithm using
\(7n/4+O(1)\) flips on average. He conjectured that the correct
order of the excess above \(n\) is \(n/\log n\). His
Table~4 compares experimental results with \(n+n/\log_2 n\).
The next theorem proves the coefficient suggested by that comparison.

\begin{theorem}\label{thm:mean}
The mean distance in the burnt pancake graph satisfies
\begin{equation}\label{eq:mainmean}
      \E D_n=n+\frac{n}{\log_2 n}
                 + O\!\left(\frac{n\log\log n}{(\log n)^2}\right).
\end{equation}
A randomized polynomial-time algorithm attains this upper bound
in expectation over the input and its random choices.
\end{theorem}

This proves Cibulka's conjecture~\cite[Conjecture 1]{C}.
Section~\ref{sec:mean} also gives a concentration bound on the
\(\sqrt n\) scale. Readers interested in this theorem alone can read
the contraction argument below and the projection rule~\eqref{eq:projection}
in Section~\ref{sec:rows}, then go directly to Sections~\ref{sec:tilt}
and~\ref{sec:mean}.

\subsection{Common adjacencies and approximation}

Each pancake \(i\) has two distinguishable ends. Read them in a fixed
order in \(+i\) and in reverse order in \(-i\). An \emph{internal
adjacency} is an unordered pair of ends that touch. For example,
\((2,3)\) and \((-3,-2)\) give the same adjacency, whereas \((3,2)\)
gives a different one. A flip preserves every adjacency inside the
prefix and can change only the adjacency at the cut.

Suppose \(P,Q\) have \(c\) common internal adjacencies. They form paths,
including isolated pancakes. Contract each path to a single signed item,
oriented positively in the direction in which it occurs in \(Q\).
For the resulting stacks \(P',Q'\) we have
\[
    N=n-c\quad\text{items},\qquad
    N-1\le d(P',Q')=d(P,Q)\le G(N).
\]
For the equality, each flip on contracted items lifts to a flip of
whole paths. Conversely, keep one representative per path in any
sequence taking \(P\) to \(Q\), even if it breaks the paths. Each
step projects to a flip or the identity. This proves Cibulka's
contraction lemma~\cite[Lemma~10]{C}. The exposed ends of a contracted
path are its original ends, so \(P',Q'\) share no internal adjacency.
Creating the \(N-1\) target adjacencies takes at least \(N-1\) flips.

Applying~\eqref{eq:main} at size \(N\) shows that for each
\(\varepsilon>0\) some constant \(C_\varepsilon\) suffices for
\[
          d(P,Q)\le (3/2+\varepsilon)(n-c)+C_\varepsilon
\]
at every size. For large \(N\) the error in~\eqref{eq:main}
is small compared with \(N-1\). For bounded \(N\) we can solve the
contracted problem exactly. This gives the following consequence
(Section~\ref{sec:algorithm}).

\begin{corollary}\label{cor:approx}
For every fixed \(\varepsilon>0\), a randomized algorithm running
in expected polynomial time takes any two signed stacks \(P,Q\)
and returns a sequence from \(P\) to \(Q\) of length at most
\((3/2+\varepsilon)d(P,Q)\).
\end{corollary}

Labarre and Cibulka~\cite{LC} discuss the factor-two approximation
and give an exact algorithm for simple signed permutations.
Fertin, Jean and Labarre~\cite[Section~4]{FJL} also discuss improving
the factor two for signed prefix reversals.

\subsection{Why the coefficient is \texorpdfstring{\(3/2\)}{3/2}}

In the diameter proof, write \(P,Q\) for the contracted stacks of
\(N\) items. Qin, Sun and Wang~\cite{QSW} obtained an upper bound
of \((4/3+o(1))n\) for the ordinary pancake graph by working from
both stacks towards a common intermediate stack. We adapt this
construction to signed stacks. On each side we plan sequences of
flips called \emph{rows}. The two ends of each item now have
prescribed identities, so a proposed pair of flips may work in
only one order or in neither.

\subhead{Counting visits}
Choose a set \(E\) of adjacencies of \(Q\) and a set \(F\) of
adjacencies of \(P\). On each side we keep some adjacencies and
create the ones kept on the other side. A \emph{visit} is a flip at
a designated original adjacency. We visit each designated adjacency
once.
\[
\begin{array}{@{}c c c c@{}}
\text{Starting stack} & \text{Keep} & \text{Create} &
        \text{Upper bound on visits}\\ \midrule
P & F & E & N-|F|\\
Q & E & F & N-|E|
\end{array}
\]
The paths formed by \(E\cup F\) are then common to both stacks.
Once we put these paths in the same order and orientation on both
sides, we can undo the flips on \(Q\). Thus we seek a plan with
\[
   |E|+\E|F|\ge N/2-O(N/t),
   \qquad \E[\text{extra flips}]=O(N/t),
\]
where \(t\) will be of order \(\log N\). The resulting expected cost
is at most \(2N-N/2+O(N/t)\).

\subhead{Finding enough adjacencies}
We divide \(P\) into \(\lambda=\lceil N/t\rceil\) intervals and
work with the \(N-\lambda\) adjacencies inside them. Each early pair
of visits cuts two such adjacencies and creates one edge of \(E\).
After \(p\) pairs, keeping half of the remaining adjacencies would give
\[
           p+\frac{N-\lambda-2p}{2}
              =\frac N2-\frac{\lambda}{2}
              =\frac N2-O(N/t).
\]
We stop making pairs when at most \(N/t\) requests for adjacencies
of \(Q\) can still be met by a pair of visits on \(P\).
Section~\ref{sec:source} uses the other requests to group the
remaining cuts into chains. Each chain of \(m-1\) cuts of \(P\)
gives a group of \(m\) cuts on \(Q\). We plan visits in both directions
and count the adjacencies created by the two plans together
(Sections~\ref{sec:weights}--\ref{sec:local}). The order matters.
In Figure~\ref{fig:chains} the first group processed recovers no
adjacencies and the second recovers all three of its candidates.

\subhead{Paying for the extra flips}
A row of \(k\) visits creates \(k-1\) prescribed adjacencies and
leaves two free ends. To make longer rows, we
must be able to pair these ends on both sides at the same time.
Section~\ref{sec:schedule} shows that the random choice of directions
can yield many edges of \(F\) while keeping the total imbalance
between the two types of ends small. Appendix~\ref{app:joining}
pairs these ends to join rows, leaving \(O(N/t)\) rows on average.
Appendix~\ref{app:execute} executes them at an expected extra cost
of \(O(N/t)\). This last step uses the method of Section~\ref{sec:tilt}
to restore a uniform order after each row. The same method removes
the bias from a run of greedy flips in the mean-distance proof.

Both proofs are self-contained. The bounds require no computer search.

\section{Rows, schedules and the cost of joining}\label{sec:rows}

We first test each row of flips separately, allowing a different
arrangement of the pieces for each test. Lemma~\ref{lem:joining}
bounds the cost of carrying out the entire schedule on each stack.

\Needspace{6\baselineskip}
\subhead{Pieces and cuts}
Divide each stack into intervals. Within an interval designate each
adjacency either to be retained throughout or to be cut later. We call
the latter a \emph{cut} and the two ends that meet there its \emph{slots}.
A cut is \emph{pending} until we visit it. We may contract the retained
adjacencies separately on each side.

At any stage the specified adjacencies are the retained edges, the
pending cuts and the new adjacencies prescribed so far. They form
disjoint paths called \emph{pieces}, including isolated items. Initially
the pieces are the intervals. We may ignore any incidental adjacencies
between pieces.

\subhead{Rows}
A \emph{row} lists distinct pending cuts in the order we visit them.
At each cut we designate one slot as the \emph{output} and the other as
the \emph{input}. To visit the cut, its output must come first when we
read the stack from the top. We flip the prefix ending at that output,
bringing it to the top. At the next visit this top end comes to rest against the next input. We call the new adjacency a
\emph{contact}.

Thus a row of \(k\ge1\) visits with outputs \(x_i\) and inputs \(y_i\)
replaces the \(k\) cuts by \(k-1\) contacts,
\[
  \bigl\{\{x_i,y_i\}:1\le i\le k\bigr\}
  \quad\longrightarrow\quad
  \bigl\{\{x_i,y_{i+1}\}:1\le i<k\bigr\}.
\]
The first input \(y_1\) and last output \(x_k\) remain free. We mark
them \(-\) and \(+\), respectively, ignoring the incidental adjacency
that the first flip may create.

The row \emph{works} if some order and orientations of the current
pieces permit all its visits. The resulting specified edges then form
paths, since they occur in the test stack. There is one more piece
than before, since we have removed one more edge than we added.
Reversing the list of visits and exchanging inputs and outputs
preserves the contacts. We must test the reversed row separately.

\subhead{Projection}
We can test a row by recording only the cuts it visits. More generally,
choose any subset of pending cuts and label the slots of each chosen
cut \(i\) by \(i\) and \(-i\). These are names for the two slots.
They are independent of the marks left by a row. Read each piece in
order, recording the first slot of each chosen cut. Each nonempty list of
signed entries is a \emph{band}. Turning over the piece reverses
the order of the entries and changes their signs,
\[
              \rev{(x_1,\ldots,x_k)}=(-x_k,\ldots,-x_1).
\]
Consecutive entries \(x,y\) in a band give a \emph{projected link}
between the slots \(-x\) and \(y\). Following the piece between these
slots encounters no other chosen cut. In the projection to \emph{all}
pending cuts we call these simply \emph{links}.

A row \emph{uses} the pieces containing its cuts just before it begins.
To test the row, project onto its cuts. Each piece it uses gives one
band. Concatenate these bands in any order and orientations to obtain a
\emph{presentation}. A visit with output \(x\) requires the entry \(x\)
in the current list. It removes that cut, turns over the preceding
cuts and leaves the following ones unchanged,
\begin{equation}\label{eq:projection}
                        A\,x\,B\ \longmapsto\ \rev A\,B .
\end{equation}
For example, the arrows below show the successive outputs of a
working row.
\[
 (1,-3,2)\xrightarrow{1}(-3,2)\xrightarrow{2}(3)
      \xrightarrow{3}().
\]
This test is exact. Any presentation can be realized by ordering and
orienting its pieces, inserting the pieces with no chosen cut anywhere.

Omitting a cut from a projection merely skips over it. Splitting
the piece at that cut can separate the band into two shorter bands.
Such a split preserves any successful test, since we can concatenate
the shorter bands in their original order and
orientations~\cite[Remark~2]{QSW}.

\subhead{Rounds and classes}
A \emph{schedule} is a sequence of working rows that visits each
initial cut once. We group consecutive rows into \emph{rounds}. Fix an
integer \(t\ge3\), to be chosen later, and put
\begin{equation}\label{eq:ell}
                              \ell=12t^3 .
\end{equation}
A round is \emph{separated} if, just before each row, every cut of
that row is at distance greater than \(\ell\) from every cut of a
later row in the same round. We measure the minimum graph distance
between incident items along the current pieces, after contracting the
retained edges on the given side. Cuts on distinct pieces have
infinite distance.

A \emph{class} is a round whose rows use pairwise disjoint sets of
pieces at the start of the round. Its rows can be performed in any
order, so every class is separated. We allow separated rounds when
planning, to accommodate long pieces, and obtain classes before
execution.

\subhead{Matching the two schedules}
Suppose that both schedules finish with the same specified paths,
including the same physical ends even for singleton paths. Each free
end has a mark on each side, except on a side where it was originally
an interval boundary. Group the ends marked on both sides into
\emph{cells} according to the pair of rounds that gave them their
marks. In cell \(C\) let \(S_P(C)\) and \(S_Q(C)\) be the sums of the
marks on the two sides, counting \(+\) as \(1\) and \(-\) as \(-1\).
The total imbalance is
\begin{equation}\label{eq:imbalance}
                  \Delta=\sum_C \bigl(|S_P(C)|+|S_Q(C)|\bigr).
\end{equation}

\begin{lemma}[Joining fixed schedules]\label{lem:joining}
Suppose each side starts with at most \(\lambda\) intervals and has
a schedule of at most \(t^{12}\) separated rounds. Each row has at
most \(t\) visits, and in its test at most four entries lie in bands
of length at least two. The contacts made on \(P\) are precisely the
edges \(E\) retained on \(Q\), and those made on \(Q\) are precisely
the edges \(F\) retained on \(P\). Suppose \(E\cap F=\varnothing\) and
\begin{equation}\label{eq:size}
                              N\ge 2^{128t}.
\end{equation}
Then a randomized procedure produces a sequence from \(P\) to \(Q\)
in expected polynomial time, with expected length at most
\begin{equation}\label{eq:transfer}
             2N-|E|-|F|+80\lambda+20\Delta+250N/t .
\end{equation}
\end{lemma}

The term \(2N-|E|-|F|\) bounds the total number of visits.
To reduce the extra cost, we join rows by pairing ends in the same
cell. For a join to work on both sides, one end must be an output
and the other an input on each side. Thus
\((+,+)\) pairs with \((-,-)\), and \((+,-)\) with \((-,+)\).
Appendix~\ref{app:joining} proves the lemma by extending the joining
argument of~\cite[Sections 5.2--5.3]{QSW}.

\section{The first schedule and the remaining chains}\label{sec:source}

Partition the source \(P\) into \(\lambda=\lceil N/t\rceil\) intervals
of size at most \(t\). Initially treat all their internal adjacencies
as pending. First we use pairs of visits on \(P\) to create adjacencies
of the target \(Q\). We then plan on \(Q\) to decide which of the
remaining adjacencies of \(P\) to retain.

\subsection{Two visits for one target adjacency}

A \emph{request} is an adjacency of \(Q\) joining slots of two pending
cuts of \(P\). Regard the pending cuts as vertices and the requests as
edges. This multigraph has maximum degree two, since each slot belongs
to at most one adjacency of \(Q\). A loop would be a common adjacency,
and all such adjacencies have been contracted. Visiting a cut removes
its vertex and all incident requests.

Read a piece in either direction, calling the slots of its \(i\)-th
pending cut \(L_i,R_i\) in that order. A request on the same piece is
\emph{inward} if it joins \(R_i\) to \(L_j\) for \(i<j\). These slots
face each other in either reading. In fact \(j\ge i+2\). If \(j=i+1\),
the path between the two slots already consists entirely of items and
contacts from \(Q\). The requested adjacency would close a cycle in \(Q\).

A row visiting just the two cuts can make the requested adjacency
if and only if the request is not inward.
For cuts on different pieces, place the pieces in visit order, each
with its intended output first. For cuts on one piece use the following
choices, with \(i<j\).
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \text{Request} &\text{Visit order}&\text{Outputs in order}\\[2pt]
 \{L_i,R_j\} & i,j & L_i,L_j\\
 \{L_i,L_j\} & j,i & L_j,R_i
\end{array}
\]
In the second row the first flip turns cut \(i\) over. Two right
slots reduce to two left slots by reversing the reading. For an inward
request, visiting \(i\) first would require \(R_i\) as output. We
would have to reverse the piece, putting \(R_j\) before \(L_j\).
The first flip would then turn cut \(j\) over, leaving \(L_j\) as
output when we need it as input. The other order fails by symmetry.

\begin{lemma}\label{lem:first}
Using \(O(t^2\ell)\) separated rounds of two-visit rows, we can leave
at most \(N/t\) requests that are not inward. The rounds remain
separated if we designate any subset of the surviving cuts as retained
from the beginning.
\end{lemma}

\begin{proof}
Stop as soon as at most \(N/t\) requests are not inward. In each round
start with no reservations and choose any request that is not inward
and uses no reserved cut. Just before the row for this request,
reserve every pending cut at distance at most
\[
                            b=t(\ell+1)
\]
from either chosen cut, measuring distances on the original \(N\)
items in the current pieces. Keep the reservations even as the pieces
change. When no eligible request remains, begin a fresh round.

A row reserves at most \(4b+6\) cuts, since the pieces are paths.
At the end of any round except the last, every remaining request that
is not inward meets a reserved cut. Each reserved cut meets at most
two requests. Thus the number of rows in that round exceeds
\[
              \frac{N/t}{2(4b+6)}\ \ge\ \frac{N}{16tb}.
\]
There are at most \(N/2\) rows in total, hence at most \(1+8tb\) rounds.

Consider a cut of a later row in the same round. It was pending at the
current row and avoided that row's reservation. Any edges subsequently
chosen for retention lie within the initial intervals, so each
contracted item contains at most \(t\) original items. A path of length
at most \(\ell\) after contraction would therefore lift to a path on
at most \(t(\ell+1)=b\) original items, contradicting the reservation.
The row tests themselves are unchanged since the retained edges were
never visited.
\end{proof}

\subsection{A chain becomes a unit on the other side}\label{sec:chains}

Let \(p\) be the number of rows in Lemma~\ref{lem:first} and
\(E\) the set of their \(p\) contacts. The \(\lambda\) initial
intervals contained \(N-\lambda\) cuts, so
\[
             \#\{\text{pending source cuts}\}=N-\lambda-2p.
\]
To construct the units, temporarily contract \(E\) on both sides.
Each stack now has \(N-p\) items. Each item is a path of \(Q\), and
pending cuts separate consecutive items in each source piece.
Divide the resulting order on \(Q\) into at most \(\lambda\) intervals
of at most \(t\) items. Their internal adjacencies are the target cuts.

Exclude both source cuts of each remaining request that is not inward.
Also exclude any pending source cut with a slot that belongs to no
target cut. At most two ends per target interval are missed this way.
On the cuts left for consideration, form a graph using the target
cuts joining their slots. Every edge is of the form \(R_i,L_j\) in
a source piece, with \(j\ge i+2\). Direct it from \(i\) to \(j\).
Each vertex has in-degree and out-degree at most one, and directed
cycles are impossible. Thus the components are increasing chains,
including isolated vertices.

Finally exclude every \(t\)-th vertex along each chain. The remaining
chains have at most \(t-1\) vertices. Call these vertices
\emph{candidates}. In order, the three exclusions remove at most
\(2N/t\), \(2\lambda\) and \(N/t\) source cuts. Thus the number \(z\)
of excluded cuts and the number \(u\) of candidates satisfy
\begin{equation}\label{eq:candidates}
           z\le 3N/t+2\lambda,\qquad u=N-\lambda-2p-z.
\end{equation}

For a chain \(i_1<\cdots<i_{m-1}\), group the target cuts incident
with its slots into a \emph{unit}. Number the cut at \(L_{i_1}\)
first and the cut at \(R_{i_{m-1}}\) last. The intervening cuts are
\[
           \{R_{i_j},L_{i_{j+1}}\}\qquad (1\le j\le m-2).
\]
There are exactly \(m\) distinct cuts, since any further coincidence
would give another edge of the component or a loop. Different units
are disjoint for the same reason. Each unused target cut forms a unit
of size one. All units have size at most \(t\).

Within a unit label the two slots of its \(j\)-th cut \(+j,-j\) so that
\begin{equation}\label{eq:names}
            +j=L_{i_j},\qquad -(j+1)=R_{i_j}
                   \qquad(1\le j<m).
\end{equation}
These equalities identify physical ends of items. The labels are
local to the unit. The slots \(-1,+m\) are \emph{spare}. In a
singleton unit both slots are spare, so label them arbitrarily.

This labelling turns the task on \(Q\) into a problem about consecutive
indices. By~\eqref{eq:names}, the contact
\[
          \{+j,-(j+1)\}=\{L_{i_j},R_{i_j}\}
\]
recovers the candidate \(i_j\), allowing us to retain it from the
outset on \(P\). Figure~\ref{fig:chains} illustrates the correspondence.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=1cm,>=Stealth,
    cut/.style={draw=slate,fill=white,rounded corners=2pt,
      minimum width=9mm,minimum height=6.6mm,inner sep=0pt}]
  \draw[slate,line width=.65pt] (1,0)--(8,0);
  \foreach \i in {1,3,5,7}
     \node[cut,draw=deep,fill=deep!6] (q\i) at (\i,0) {\(\color{deep}q_{\i}\)};
  \foreach \i in {2,4,6,8}
     \node[cut,draw=fire,fill=fire!6] (q\i) at (\i,0) {\(\color{fire}q_{\i}\)};
  \foreach \i/\j/\k in {1/2/3,3/4/5,5/6/7}
    \draw[deep,line width=.85pt] (q\i.north) to[out=68,in=112]
       node[above,font=\small] {\(p_{\j}\)} (q\k.north);
  \foreach \i/\j/\k in {2/3/4,4/5/6,6/7/8}
    \draw[fire,densely dashed,line width=.9pt] (q\i.south) to[out=-68,in=-112]
       node[below,font=\small] {\(p_{\j}\)} (q\k.south);
\end{tikzpicture}
\caption{Two interlaced units for \(P=-I_9\) and \(Q=I_9\), using one
interval on each side and \(t\ge9\). Write \(p_i,q_i\) for the cuts after position
\(i\) in \(P,Q\). The arcs record which two target cuts can recover
each candidate \(p_i\). The horizontal segments represent links between
successive cuts of \(Q\).}
\label{fig:chains}
\end{figure}

\subsection{Links at the start of a unit}\label{sec:direct}

Initially each link between pending target cuts goes across one
contracted item. Call these links \emph{direct}. We will maintain the
following invariant after each target row.
\begin{quote}
\itshape The links among all pending target cuts are exactly the initial
direct links whose two cuts are still pending.
\end{quote}
The invariant concerns all pending cuts. Projecting to one unit may
bypass cuts of other units and give further projected links.

Call the slots in~\eqref{eq:names} \emph{requested}. A unit is
\emph{exceptional} if a spare slot belongs to one of the \(z\) excluded
source cuts. There are at most \(2z\) exceptional units.

\begin{lemma}\label{lem:direct}
No direct link connects two requested slots of the same unit.
In a nonexceptional unit the only possible direct links from a spare
slot to a requested slot of that unit are
\(\{-1,-m\}\) and \(\{+1,+m\}\). At most one of these occurs.
\end{lemma}

\begin{proof}
For a singleton unit the claims are vacuous. Otherwise the requested
slots are the ends on either side of the cuts of one
chain in a source piece. The two sides of a cut belong to different
items, and no two cuts of the chain are consecutive. Thus all the
requested slots lie on distinct items.

A spare slot belongs to no candidate, by the definition of the units.
In a nonexceptional unit it is therefore a free end of a current source
piece. If the other end of its item is requested in this unit, that
item must be the first or last of the piece containing the chain.
The requested slot can only be \(L_{i_1}=+1\) or \(R_{i_{m-1}}=-m\).
A direct link cannot join two slots of the same target cut. This leaves
just the two listed possibilities. Both together with cuts \(1,m\)
would close a cycle in \(Q\).
\end{proof}

\section{Weights and directed plans}\label{sec:weights}

Process one unit at a time. For a unit of size \(m\), call
\(\{+j,-(j+1)\}\) \emph{contact \(j\)} for \(1\le j<m\).
We construct two alternative plans for the unit. Their combined
number of contacts will determine how many candidates we can recover
on average.

\subhead{Weights}
Call a slot \emph{unlinked} if it has no link in the projection to
\emph{all} pending cuts. At the start of each unit set
\[
 \omega_j=\ind{\text{slot }+j\text{ is unlinked}}
       +\ind{\text{slot }-(j+1)\text{ is unlinked}}.
\]
This completes the definition for exceptional units.

In a nonexceptional unit we make one adjustment. Call a link of either
form in Lemma~\ref{lem:direct} a \emph{special link}. If it is
\(\{-1,-m\}\), set \(\omega_{m-1}=1\) regardless of the number of unlinked
slots. If we make contact \(m-1\), we must visit cut \(1\) in the
same row or an earlier row. For \(\{+1,+m\}\) set \(\omega_1=1\) and
impose the analogous rule on contact \(1\) and cut \(m\). Call the
contact subject to this rule \emph{special} and every other contact
\emph{ordinary}. The reflection
\begin{equation}\label{eq:mirror}
         +j\longmapsto -(m+1-j),\qquad -j\longmapsto +(m+1-j)
                \qquad(1\le j\le m)
\end{equation}
interchanges the two rules.

\subhead{Plans}
A plan partitions \(1,\ldots,m\) into intervals, one row per interval,
and specifies an execution order for the rows. The outputs on an
interval \([a,b]\) are
\[
 \begin{array}{ll}
      a,a+1,\ldots,b & \text{in a forward plan},\\
      -b,-(b-1),\ldots,-a & \text{in a backward plan}.
 \end{array}
\]
Both orders make contacts \(a,\ldots,b-1\). Each boundary between
intervals, or \emph{break}, omits the contact there. We may use
different partitions and row orders for the two plans.

\begin{lemma}[Unit lemma]\label{lem:unit}
Every unit has a working forward plan and a working backward plan,
each visiting every cut once. Together they make at least
\(\sum_{j=1}^{m-1}\omega_j\) contacts, counting a contact made in both
plans twice. They omit every zero-weight contact, satisfy the ordering
rule for a special link, and preserve the link invariant after every row.
In each row test at most four entries lie in bands of length at least two.
\end{lemma}

Section~\ref{sec:local} proves the lemma. To see why these weights
suffice, suppose that for every two units joined by a direct link,
each precedes the other with probability \(1/2\). By the invariant a
requested slot linked to another unit is unlinked at its turn exactly
when that other unit goes first. An initially unlinked slot stays unlinked.
Hence each such slot contributes at least \(1/2\) in expectation
under the unadjusted rule.

By Lemma~\ref{lem:direct}, the only remaining possibility is a direct
link to a spare slot in the same unit. In a nonexceptional unit its
contact receives weight one by the special rule. In an exceptional
unit at most two requested slots can have such links, reducing the
expected contribution by at most \(2\cdot\tfrac12=1\) per unit
relative to the estimate above. There are \(u\) proposed contacts
and at most \(2z\) exceptional units. Thus the total weight \(W\)
over all units satisfies
\begin{equation}\label{eq:wt}
                  \E W\ge u-2z.
\end{equation}
Choosing the two directions with equal probability therefore recovers
at least \(\E W/2\ge u/2-z\) candidates in expectation.
Section~\ref{sec:schedule} arranges this symmetry while keeping the
number of rounds small.

\begin{example}
In Figure~\ref{fig:chains} the only requests on the source piece
connect \(R_i\) to \(L_{i+2}\). The end cuts \(p_1,p_8\) are excluded.
The two chains of candidates are \((2,4,6)\) and \((3,5,7)\). Every
requested slot is linked to the other unit. The unit processed first
has weights \((0,0,0)\), and the second has weights \((2,2,2)\).
Thus either order recovers exactly three of the six candidates.
\end{example}

\section{Proof of the unit lemma}\label{sec:local}

A single cut can be visited in either direction. For a unit with
\(m\ge2\) cuts, each plan starts with \(m-1\) possible contacts.
The task is to show that the two plans together need at most
\[
                     2(m-1)-\sum_{j=1}^{m-1}\omega_j
\]
breaks. We may reflect
the labels by~\eqref{eq:mirror} so that the special link, if present,
is \(\{-1,-m\}\).

\subsection{Why links can only disappear}

First we show that omitting the zero-weight contacts and obeying the
special ordering rule preserve the link invariant. Temporarily
remove all pending cuts. Each remaining path segment has at most
two pending slots at its ends. Two such slots give a link, and a lone
slot is unlinked.

A row joins some segments by contacts. A new link between surviving
cuts would trace a path through at least one contact. At each such
contact, the path must be able to continue along both incident
segments. We check that this is impossible.
\begin{itemize}
\item Each ordinary contact we make has a slot that was unlinked at the
start of the unit. Since previous rows have created no links, that
slot is still unlinked.
\item At a special contact the slot \(-m\) is unlinked if cut \(1\) was
visited earlier. If cut \(1\) is in this row, the segment at \(-m\) ends
at its spare slot \(-1\), which is left unused.
\end{itemize}
Old links between surviving cuts are untouched. This proves the
invariant by induction on the rows.

For later tests, fix a set \(S\) of cuts that remain pending. To
obtain its projected links, draw the surviving direct links and add
an edge between the two slots of each pending cut outside \(S\).
Two slots of \(S\) are linked in the projection exactly when they
are connected in this graph. Visiting cuts outside \(S\) only
deletes vertices and edges. A band on \(S\) may therefore split,
but no new projected link on \(S\) can form. By
Section~\ref{sec:rows}, any successful row test on \(S\) stays valid.

\subsection{Counting breaks in a positive run}

Break at every zero-weight contact in both plans. Call the resulting
intervals \emph{positive runs} and process them from left to right
in both plans. A run of \(h\) cuts with \(B\) contacts of weight one
has \(h-1-B\) contacts of weight two. If the two plans make at most
\(B\) breaks within the run, together they make at least
\[
            2(h-1)-B=B+2(h-1-B)
\]
contacts, as required by Lemma~\ref{lem:unit}. In what follows,
\emph{cost} means the number of breaks in the two plans combined.

If the unit has a special link and a zero-weight contact, cut \(1\)
goes before the last run. Thus \(-m\) is already unlinked when we reach
contact \(m-1\). The only \emph{special run} is therefore a whole
unit with a special link and no zero-weight contact. All other runs
are ordinary.

Project the current pieces to the run at its start. The invariant
makes the projection independent of all directions chosen earlier.
A slot is \emph{occupied} if it meets a link in this projection.
Such a slot was linked in the full projection at the start of the
unit, since a path to another cut of the run must first reach some
pending cut. Hence a contact of weight two has no occupied slots,
and an ordinary contact of weight one has at most one.

Let \(r\) count the projected links in the run.
A band of length \(k\) contributes \(k-1\). An entry in a band of
length one is \emph{isolated}. Exactly two slots of the run lie
outside its internal contacts, and only the special contact can
have two occupied slots. Counting the two ends of each link gives
\begin{equation}\label{eq:budget}
       2r\le
       \begin{cases}
          B+2 & \text{in an ordinary run},\\
          B+3 & \text{in a special run}.
       \end{cases}
\end{equation}

\subhead{A first construction}
Scan the indices in increasing order. Break just before each index whose band
has already appeared in the scan. This costs \(r\) breaks
per direction. Within each resulting interval, all cuts lie on distinct
pieces. Place the pieces in visit order with their desired outputs
first. These tests remain valid as earlier rows are performed.
By~\eqref{eq:budget} we need to save at most two of the \(2r\) breaks
in an ordinary run and at most three in a special run.

Two observations will let us combine smaller constructions.
\begin{itemize}
\item Splitting at a boundary costs two breaks. If \(q\) bands
have indices on both sides, projecting separately to the two
parts gives
\[
                   \#\{\text{links on the left}\}+\#\{\text{links on the right}\}=r-q.
\]
Indeed each such band contributes one less in total. Visits in
one part can only decrease the number of links in the other.
\item Presentations on disjoint pieces concatenate in visit order.
The first part of the row leaves the second presentation untouched.
After that, erasing the material from the first part after each flip
gives exactly the test on the second part. In particular we may
attach isolated entries to either end of a row.
\end{itemize}

\Needspace{13\baselineskip}
\subsection{Two or three entries in one band}\label{sec:pairs}

\subhead{Two entries}
Suppose a band has indices \(a<b\) and all \(g=b-a-1\) intervening
entries are isolated. Orient the band to read \((\sigma a,\tau b)\)
with \(\sigma,\tau\in\{+1,-1\}\). The table gives sufficient conditions
for the interval \([a,b]\) to work in a single row.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Gap \(g\) & Forward & Backward\\
\midrule
\(0\) & \(\tau=1\) & \(\sigma=1\)\\
\(1\) & \(\tau=-1\) or \(\sigma=\tau=1\) & \(\sigma=-1\) or \(\sigma=\tau=1\)\\
\(\ge2\) & all signs & all signs\\
\bottomrule
\end{tabular}
\end{center}

For the forward test turn the band if necessary to make \(a\) positive.
Visiting \(a\) leaves \(\tau b\) in either case,
\[
        (a,\tau b)\xrightarrow{a}(\tau b),\qquad
        (-\tau b,a)\xrightarrow{a}(\tau b).
\]
Place the intervening entries after the band in increasing order.
Visiting them turns \(\tau b\) over \(g\) times. For \(g\ge2\) we
can change this parity by replacing the last two entries \(i,i+1\)
by \(-(i+1),i\). For any preceding list \(A\), the two visits now
turn \(A\) over just once,
\[
 A\,(-(i+1))\,i\ \xrightarrow{i}\ (i+1)\,\rev A
        \ \xrightarrow{i+1}\ \rev A .
\]
For \(g=1\) and \(\sigma=\tau=1\), use \((-(a+1),a,b)\).
Reflection gives the backward column by exchanging \(\sigma,\tau\).
The only pair for which the table gives neither direction has
\(g=0\) and \(\sigma=\tau=-1\). Then both slots \(+a,-(a+1)\) are
occupied, which is impossible for an ordinary contact of positive weight.

\subhead{Three entries}
Suppose a band has indices \(a<b<c\) with only isolated entries
between them, and no contact has two occupied slots. We show that
two breaks suffice in place of four. If \(a\) or \(c\) is physically
between the other two in the band, visit that extreme index alone
first in both plans. Its deletion separates the other two, leaving
only isolated entries. All remaining indices then fit in one row
per direction. Otherwise orient the band to have absolute indices
\(a,b,c\) in that order.

Apply the table to \(a,b\) and \(b,c\). A pair working both ways
can be kept in both plans. If the two pairs work in opposite
directions, keep one in each. Either choice costs just one break
per direction. The only remaining case is that both pairs have
a single indicated direction, the same for both. For the forward
direction alone the table requires signs \((-,+)\) at gap zero or
\((+,-)\) at gap one. For the backward direction alone the signs
are reversed. Since the pairs share their middle entry, the signs
alternate and the two gaps are zero and one in some order.

By reflection and translation take \(a=1,b=3,c=4\). The following
presentations use no break in the stated direction.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \text{Band}&\text{Direction}&\text{Presentation}\\[2pt]
 (1,-3,4)&\text{forward}&(1,-3,4,2)\\
 (-1,3,-4)&\text{backward}&(-1,3,-4,-2)
\end{array}
\]
Both follow by~\eqref{eq:projection}. In the other direction take
two breaks as in the first construction.

\subsection{Ordinary runs}\label{sec:ordinary}

For an ordinary positive run with \(r\) projected links, we claim
\begin{equation}\label{eq:ordinary}
        \text{combined number of breaks}\ \le
        \begin{cases}
          0 & r=0,\\
          1 & r=1,\\
          2r-2 & r\ge2.
        \end{cases}
\end{equation}
For \(r=0\) all entries are isolated. For \(r=1\) the pair table
saves at least one break. If \(r=1\) and \(B=0\), the two occupied
slots must be the outer ones. Thus the pair consists of the first
and last indices of the run and has signs \(+,+\) in increasing
index order. It works both ways, giving the required cost zero.

Assume \(r\ge2\). If two bands cross the same boundary, split there.
The first construction on both parts, including the split, costs at
most \(2+2(r-2)=2r-2\).

Otherwise each band of length at least two has its own disjoint span,
from its least to its greatest index. Within each span, initially
separate successive indices of its band in increasing numerical
order. This gives \(r\) breaks per direction over all spans. There
is no need for breaks between spans, since the adjacent rows use
disjoint pieces and can be concatenated.

Choose two disjoint pairs of successive indices within their bands.
We can do this by taking one pair from each of two bands, or two
pairs from a band of length at least four. Each pair saves at least
one break by the table. Indeed, the intervening indices are isolated,
and any other entries physically between the pair in its band
disappear when we project to the pair's interval. If earlier visits
split the pair, its test remains valid. We use only these two savings
and keep the remaining breaks. The only case without two disjoint
pairs is a single band of length three together with isolated entries,
settled in Section~\ref{sec:pairs}. This proves~\eqref{eq:ordinary}.
For \(r\ge2\) the cost is therefore at most \(2r-2\le B\) by
\eqref{eq:budget}.

\subsection{A special run}\label{sec:special}

Here we must save up to three breaks, since \(2r\le B+3\).
Orient the band of the special link to contain consecutive entries
\(1,-m\). It crosses every boundary. Whenever we split the run,
process the part containing \(1\) first. This respects the ordering
rule and makes \(-m\) unlinked before we test the second part. Both
parts can therefore use the ordinary construction.

\subhead{Two or more bands of length at least two}
Split at a boundary crossed by another such band. At most \(r-2\)
links remain across the two parts. For \(r\ge3\) the combined cost is at most
\(2r-3\), including the split. Indeed, if exactly \(r-2\) links remain, at
least one part still contains a link and saves a further break
by~\eqref{eq:ordinary}, giving
\[
                      2+2(r-2)-1=2r-3.
\]
If fewer links remain, the first construction suffices. For \(r=2\) the split costs two
and neither part needs any further breaks. We have \(B\ge2\) in
this case. Otherwise only the outer slots \(-1,+m\) and the special
contact slots \(+(m-1),-m\) could be occupied. These involve at most
three indices, whereas two bands of length at least two need four.

\subhead{One band of length \(k=r+1\ge2\)}
For \(k=2\) the pair \((1,-m)\) saves one break by the table, enough
since \(\omega_{m-1}=1\). If \(1\) is internal to the band, visit it alone
first in both plans. This deletes two links, so the same cost
calculation applies for \(r\ge3\). For \(r=2\) the band then ends
at \(-m\), leaving \(+m\) unoccupied. Counting the occupied slots
gives \(4\le B+2\), so again two breaks suffice.

We may now assume the band starts with \(1,-m\) and \(k\ge3\).
Let \(a\) be its second smallest absolute index. Split just after
\(a\). The first part has only the pair \(1,a\) and costs at most
one additional break. The remaining part has at most \(k-3\) links.
For \(k\ge5\), \eqref{eq:ordinary} bounds the total cost by
\[
                  2+1+\bigl(2(k-3)-2\bigr)=2r-3\le B.
\]
It remains to check \(k=3,4\).

\subhead{Three entries}
If the band is \((1,-m,-a)\), visit \(1\) alone first. Turning over
the remaining pair gives \((a,m)\), which works both ways. If the
band is \((1,-m,a)\), the first pair \(1,a\) works both ways.
Thus two breaks suffice. If \(B=1\), equality in~\eqref{eq:budget}
forces both slots of the special contact and both outer slots to
be occupied. Hence the band must be \((1,-m,m-1)\).
In the forward direction use a single row with presentation
\[
                 \rev{(2,\ldots,m-2)}\, (1,-m,m-1).
\]
The overlined list is empty if \(m=3\). Visiting \(1\) and then
the isolated entries in increasing order leaves \((-m,m-1)\).
Visiting \(m-1\) leaves \((m)\) in the projection. The backward plan
keeps its one break after \(m-1\).

\subhead{Four entries}
Write the indices as \(1<a<b<m\). Splitting after \(a\) costs
two, and each of the two pairs costs at most one further break.
Only \(B=3\) requires an improvement, since \(2r=6\le B+3\).
Equality in~\eqref{eq:budget} forces both \(+m\) and \(+(m-1)\)
to be occupied. In particular \(b=m-1\).

If \(a\) occurs before \(b\) in the band, deleting \(a\) separates
\(b\) and \(m\), so the second pair costs zero. Otherwise the band
reads \((1,-m,\pm b,\pm a)\). A positive \(a\) makes the first
pair work both ways. A negative \(b\) makes the second pair work
both ways, since \((-m,-b)\) turns over to \((b,m)\).
If \(a\ge4\), the first gap has size at least two. The remaining
cases are therefore
\begin{equation}\label{eq:four}
                (1,-m,b,-a),\qquad b=m-1,\quad a\in\{2,3\}.
\end{equation}

If \(b=a+1\), use the backward presentation
\((2,\ldots,a,-b,-1)\) for the interval \([1,b]\), followed by
\((-m)\). Visiting \(-b\) leaves \((-a,\ldots,-1)\), so this costs
one break. In the forward plan split after \(a\). The last pair
reads \((-b,m)\) and works forward, giving at most two forward
breaks.

If \(b>a+1\), choose a presentation \(T\) of the isolated entries
\(a+1,\ldots,b-1\) so that their increasing visits turn a preceding
prefix over an odd number of times. For a gap of odd size use
increasing order. For a gap of even size change the last two entries
as in Section~\ref{sec:pairs}. Use the following forward presentations,
with a slash separating successive rows.
\[
 \begin{array}{c@{\qquad}l}
  a=2 & (1)\ \big/\ (2,-b,m)\,T\\[2pt]
  a=3 & (1,-m,b,-3,2)\,T
 \end{array}
\]
In the first line, visiting \(1\) leaves the band \((-m,b,-2)\),
which we turn over for the second row. In both lines,
after visiting \(a\) the rest of the test is
\[
 (-b,m)\,T \xrightarrow{a+1,\ldots,b-1} (-m,b)
                \xrightarrow{b} (m)\xrightarrow{m}().
\]
For \(a=2\) the first pair works backward, giving at most two
backward breaks. For \(a=3\) we can use all three backward breaks
of the first construction. Figure~\ref{fig:special} gives an example.

\subhead{Number of nonisolated entries in a row}
The first construction uses none. In an ordinary run, nonisolated
entries come from at most two selected pairs or a single triple.
Concatenating across disjoint spans introduces no further repetition. In a special run we either split into ordinary parts
or use a single band of length at most four. Earlier rows can only
remove projected links. Thus every row has at most four nonisolated
entries, completing the proof of Lemma~\ref{lem:unit}.
\hfill\(\square\)

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
    slot/.style={font=\small,inner sep=1.5pt},
    box/.style={draw=deep,line width=.55pt,rounded corners=2pt,fill=deep!4}]
\foreach \x/\a/\b in {0/1/{-1},2.6/{-6}/6,5.2/5/{-5},7.8/{-3}/3,10.6/2/{-2},12.5/4/{-4}} {
 \draw[box] (\x-.76,-.31) rectangle (\x+.76,.31);
 \node[slot] at (\x-.36,0) {\(\a\)};
 \node[slot] at (\x+.36,0) {\(\b\)};
 \draw[slate!60] (\x,-.22)--(\x,.22);
}
\draw[fire,line width=1.35pt] (.76,0)--(1.84,0);
\draw[slate,dashed,line width=.8pt] (3.36,0)--(4.44,0) (5.96,0)--(7.04,0);
\node[font=\footnotesize,fire] at (1.30,.6) {special link};
\node[font=\footnotesize,slate] at (5.20,.6) {via other pending cuts};
\node[font=\footnotesize,slate] at (11.55,.6) {isolated};
\end{tikzpicture}
\caption{The case \(a=3,m=6\) of~\eqref{eq:four}. Each box is a cut
with its two slots. The band is \((1,-6,5,-3)\). If all slots outside
the three displayed links are unlinked, the weights are
\((2,1,2,1,1)\). The forward presentation \((1,-6,5,-3,2,4)\)
makes all five contacts. Backward rows with outputs
\((-1),(-3,-2),(-5,-4),(-6)\) make two, attaining the combined
requirement of seven.}
\label{fig:special}
\end{figure}

\Needspace{11\baselineskip}
\section{Balancing the two schedules}\label{sec:schedule}

The unit lemma gives two possible plans for each unit. We must choose
an order of the units and a direction for each. In view of Lemma~\ref{lem:joining}, the aim is to achieve
\[
         |E|+\E|F|\ge N/2-O(N/t),\qquad \E \Delta=O(N/t)
\]
with the same random choices. The first estimate saves visits.
The second bounds the cost of matching free ends. Throughout this section we assume
\(t\ge3\) and \(N\ge 2^{128t}\).

\subsection{Ordering the units and choosing the retained edges}

\subhead{Processing units in groups}
Form a graph on the units of \(Q\). Two units are adjacent if each has
a cut in the same initial target interval. A unit has at most \(t\)
cuts and an interval has at most \(t\) cuts, so the maximum degree
is at most \(t^2\). By the link invariant, all pending cuts on a
current piece come from one initial interval. Thus nonadjacent units
use disjoint pieces, even as their rows are processed. Call a group
of units processed together a \emph{window}.

Assign each unit independently and uniformly to one of \(t^3\) windows.
Defer a unit if any neighbor receives the same window. Place the
deferred units in at most \(t^2+1\) additional windows using a fixed
greedy coloring of the graph. Units in a given window now use disjoint
pieces. By the union bound,
\[
  \Pr(\text{a given unit is deferred})\le\frac{t^2}{t^3}=\frac1t,
  \qquad
  \E[\text{number of deferred cuts}]\le\frac Nt .
\]
The second inequality follows by summing the first over cuts, each
of which belongs to just one unit.

\subhead{Two choices of direction}
Use one fair coin to decide whether to read the entire list of windows
in forward or reverse order, including the additional windows.
Units connected by a direct link occupy distinct windows. Even for
fixed assignments to windows, each of these two units precedes the
other with probability \(1/2\). This gives the symmetry used
in~\eqref{eq:wt}.

Now fix the order. For each unit, the link invariant determines the
projected bands and weights from the set of units preceding it.
To identify a special link, use the projection to \emph{all} pending
cuts, since a link in the projection to the unit alone may pass
through other units. We can therefore fix both plans of
Lemma~\ref{lem:unit} for every unit before choosing any of their
directions.

Choose one plan per unit by independent fair coins, including in
units of size one. Let \(F\) consist of the candidates recovered by
the chosen plans. Recall that \(W\) is the total weight and that
\(u,z\) count the candidate and excluded cuts, respectively. The unit
lemma and~\eqref{eq:wt} give
\begin{equation}\label{eq:yield}
     \E\bigl[|F|\mid\text{order of units}\bigr]\ge\frac W2,
     \qquad
     \E|F|\ge\frac{\E W}{2}\ge\frac u2-z .
\end{equation}

\subhead{Completing the source schedule}
Fix the timing of the late visits before choosing \(F\). In each
piece of \(P\) after the early rows, fix a reading direction and
number \emph{all} surviving source cuts, including those eventually
retained in \(F\). Assign each cut to the round given by its index
modulo \(b+3\), where \(b=t(\ell+1)\) as in Lemma~\ref{lem:first}.

On \(P\), expand \(E\) and contract only \(F\), which we may retain
from the outset by Lemma~\ref{lem:first}.
Visit each surviving cut outside \(F\) in a row of its own in the
assigned round, choosing its direction independently and uniformly.
Two cuts of the same late round on one piece have at least \(b+2\)
intervening edges before contraction. As in Lemma~\ref{lem:first},
contracting \(F\) cannot bring them within distance \(\ell\).
Later single visits only split pieces. Hence the source rounds are
separated. Their number is at most
\[
             (1+8tb)+(b+3)\le t^{12},
             \qquad b=t(12t^3+1)\le13t^4 .
\]
Each source row has at most two visits, so the band condition of
Lemma~\ref{lem:joining} holds as well. The specified edges on both
sides are now exactly \(E\cup F\). They form paths since all these
edges occur on \(P\) at the end of the early rows.

\subsection{Balancing the signs within windows}

For now put each end marked on both sides in the cell indexed by its
source round and its \emph{whole} target window. Denote the resulting
imbalance by \(\Delta_0\). We will prove
\begin{equation}\label{eq:coarse}
                          \E \Delta_0\le 2\lambda+5N/t .
\end{equation}

\subhead{A deviation estimate}
For any one cell, let \(X_i\) denote the contribution of unit \(i\)
to a sign sum. Unit \(i\) has \(m_i\) cuts and hence \(2m_i\) slots,
so \(|X_i|\le 2m_i\). If the contributions are independent, then
for \(X=\sum_i X_i\) we have
\[
   \E|X-\E X|\le\sqrt{\operatorname{Var}X}
   \le\left(4\sum_i m_i^2\right)^{1/2}
   \le 2\sqrt{tN},
\]
since \(m_i\le t\) and \(\sum_i m_i\le N\). We also use this estimate
conditionally, specifying which choices are fixed each time.

The source has at most \(t^{12}\) rounds. Even after we subdivide
the windows below, the target will have at most
\((t^3+t^2+1)(t^2+t)\le4t^5\) rounds. Thus for one type of sign sum
the total expected deviation over all cells is at most
\[
                   2t^{24}\sqrt{tN}\le N/(5t)
\]
by~\eqref{eq:size}. We use this estimate three times for the windows
and twice more for their subdivisions.

\subhead{Early source marks}
Each early row leaves one mark of each sign. Hence each early round
has sum zero before we omit ends lacking a target mark. Only the
ends of target intervals can lack such a mark, at most \(2\lambda\)
ends in all. Every remaining early mark is at a fixed spare slot of
a target unit. Indeed, it belongs to no candidate, so it cannot be
one of the two slots of a proposed contact. This holds for every \(F\).

Before deferral each such mark is in a uniform window. If the early
source marks left in a given round sum to \(s\), the mean in each
of its \(t^3\) cells is \(s/t^3\). Thus the absolute means in that
round sum to \(|s|\), and over all early rounds they sum to at most
\(2\lambda\). The contributions of distinct units are independent
before deferral, so the deviation estimate applies. Moving one mark
on deferral changes the sum of absolute values by at most two. Since
each deferred cut has at most two marks, the expected increase is
at most \(4N/t\). Reversing the window order just permutes columns.

\subhead{Late source marks}
Condition on the entire target plan. Each late source visit receives
an independent fair direction. Its contribution to a given cell has
mean zero and absolute value at most two. There are at most \(N\)
visits, so the variance is at most \(4N\) and the same deviation
bound applies.

\subhead{Target marks}
Fix the windows and their order, including deferrals, but leave the
direction of each unit random. There are two cases.

\begin{itemize}
\item At a spare slot the source round, if any, is fixed. The two
plans give opposite signs at the slot, so the mean is zero.
\item If contact \(j\) is made, its two slots receive no target mark.
If it is omitted, the slots \(+j\) and \(-(j+1)\) receive opposite
marks. They are the two ends of the \emph{same} late source visit
and lie in the same target window. Thus their contributions to the
cell cancel, even if only one of the two plans omits the contact.
\end{itemize}

The remaining contributions are independent across units. Applying
the deviation bound a third time gives
\[
       \E \Delta_0\le 2\lambda+4N/t+3N/(5t),
\]
which implies~\eqref{eq:coarse}.

\subsection{Subdividing windows into classes}

The rows of a unit have to run in order. Give each unit an independent
uniform starting time in \(\{0,\ldots,t^2-1\}\) within its window.
Put its rows at successive times starting there.

First count times modulo \(t^2\). Fix both schedules, including the
chosen directions, before drawing the starting times. Each mark is
uniform among the \(t^2\) times in its window. If a sign sum in an
old cell was \(s\), the new conditional means therefore contribute
\[
                 \sum_{j=0}^{t^2-1}\left|\frac{s}{t^2}\right|=|s|.
\]
Summing over cells and both sides recovers \(\Delta_0\). Independence
across units lets us apply the deviation estimate once per side.

Now use actual times, allowing up to \(t\) extra times per window.
A unit has at most \(t\) rows, so the probability that one of its
rows passes the last time \(t^2-1\) is at most \(t/t^2=1/t\).
Moving an end to its actual time changes the absolute sums by at
most two on each side. There are at most \(2N\) ends, so the expected
increase is at most \(8N/t\). Each actual time gives a class on
disjoint pieces and the order within each unit is respected. Combining
the five deviation estimates gives
\begin{equation}\label{eq:fine}
          \E \Delta\le 2\lambda+\frac{4N}t+\frac{8N}t
                              +5\frac{N}{5t}=2\lambda+\frac{13N}t .
\end{equation}
We choose random windows for the units and then random starting
times within each window~\cite[Section~5.1]{QSW}.
We can choose \(F\) at random because, before the subdivision, the
two target marks of each omitted contact cancel in the same cell.

\subsection{Completion of the upper bound}

\begin{proof}[Proof of Theorem~\ref{thm:main}, upper bound]
Suppose \(t\ge3\) and \(N\ge 2^{128t}\). Choose the two schedules
as above, then use Lemma~\ref{lem:joining} conditional on them.
By~\eqref{eq:candidates} and~\eqref{eq:yield},
\[
 \begin{aligned}
     |E|+\E|F|
       &\ge p+\tfrac12(N-\lambda-2p-z)-z\\
       &=\tfrac12N-\tfrac12(\lambda+3z)
        \ \ge\ \tfrac12N-12N/t,
 \end{aligned}
\]
since \(\lambda\le 2N/t\) and \(z\le 7N/t\). In particular the
number \(p\) of early pairs cancels. By~\eqref{eq:fine},
\(\E \Delta\le 17N/t\). If \(X\) denotes the length of the resulting
sequence, then~\eqref{eq:transfer} gives
\begin{equation}\label{eq:rate}
       d(P,Q)\le\E X\le\tfrac32N+(12+160+340+250)N/t
                      \le \tfrac32N+800N/t.
\end{equation}
For \(N\ge 2^{384}\) take
\[
                          t=\left\lfloor\frac{\log_2 N}{128}\right\rfloor .
\]
This gives the claimed error in \(N\). It also gives the error in
\(n\), since \(N\le n\) and \(x/\log x\) is eventually increasing.
Bounded values of \(N\) can be handled in at most \(3N\) flips by
placing items from the bottom up.
\end{proof}

\subsection{Producing a sorting sequence}\label{sec:algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:main}, algorithmic assertion]
For \(N\ge 2^{384}\) use the choice of \(t\) above and
\(\ell=12t^3\) from~\eqref{eq:ell}. Both parameters can be computed by
integer comparisons. In each trial sample the schedules and execute
the joining procedure, keeping the first sequence of length at most
\[
                              3N/2+1000N/t .
\]
By Markov's inequality and~\eqref{eq:rate}, the probability of
accepting any one trial is at least
\[
        1-\frac{3N/2+800N/t}{3N/2+1000N/t}
        =\frac{200}{3t/2+1000}.
\]

The unit constructions, graph computations and row tests take
polynomial time. In particular
the unit rule only splits intervals, presents pairs or triples,
and applies the explicit cases of Section~\ref{sec:local}.
Lemma~\ref{lem:joining} gives expected polynomial time per trial.
With independent trials, the expected total time equals the
mean time of one trial divided by its acceptance probability.
Indeed the event that we reach a trial is independent of its cost. Uniform
integer draws can be made by rejection from the next power of two
with fewer than two attempts on average. All integers used in these
draws have polynomial bit length.

Use the elementary procedure if \(N<2^{384}\) or if \(3N\) is
already within the length bound. Lift the resulting
sequence to the original stacks. Every output has the asserted
asymptotic bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:approx}]
Recall that \(d(P,Q)\ge N-1\) after contraction. Fix a rational \(\delta\) with
\(0<\delta<\varepsilon\). If the algorithm returns more than
\((3/2+\delta)(N-1)\) flips, solve the contracted instance exactly
by exhaustive search and lift an optimum sequence. This extra
search can occur only for bounded \(N\), since the length guarantee
on the contracted instance is \(3N/2+o(N)\) for every output.
Searching all sequences of at most \(3N\) flips therefore costs
a constant depending only on \(\delta\). Contraction preserves
distance, including when \(N=1\).
\end{proof}

\section{Reweighting by rearranging blocks}\label{sec:tilt}

In both upper bounds we want to favor signed orders that admit many
useful sequences of flips. We start with a random order and must pay
for every flip that changes it. The key is to leave the order alone
whenever possible. When a change is needed, we rearrange whole blocks.
The items are contracted pancakes in Section~\ref{sec:mean} and pieces
of a schedule in Appendix~\ref{app:execute}.

\subhead{Two elementary operations}
A signed word is a signed permutation of a fixed set of distinct items.
For any subword \(A\), write \(\rev A\) for its reversal with all signs
changed. To turn over an interval \(B\) in \(ABC\), use three flips,
\[
  A\,B\,C\xrightarrow{f_{|A|+|B|}}\rev B\,\rev A\,C
      \xrightarrow{f_{|B|}}B\,\rev A\,C
      \xrightarrow{f_{|A|+|B|}}A\,\rev B\,C .
\]
Turning over the interval and then its interior exchanges its
endpoints and changes both their signs. We can correct either sign by a singleton reversal.
Thus a \emph{signed exchange}, which swaps two items and sets their
signs as desired, costs at most \(2\cdot3+2\cdot3=12\) flips.

Any signed order of \(B\) consecutive blocks at the top can be
obtained in at most \(3B\) flips at block boundaries. Place the
blocks from the bottom up. At each step bring the desired block
to the top, turn it over if needed and send it to its place.

\subhead{Reweighting}
Divide a signed word into \(B\) full blocks of equal length and a
possibly empty tail. Its \emph{fiber} consists of the \(2^B B!\)
signed rearrangements of these blocks, with the tail unchanged.
Turning a block over reverses its order and changes all its signs.

Let \(U\) be the uniform law on all signed orders of the items.
For a function \(Z\ge0\) with \(\E Z>0\), define
\[
                 U_Z(w)=U(w)\frac{Z(w)}{\E Z}.
\]
Expectations defining these laws are taken under \(U\).
When \(Z(w)\) counts the choices available at \(w\), \(U_Z\) is
the distribution of the word in a uniformly chosen pair consisting
of a word and an available choice.

\begin{lemma}[Reweighting within a fiber]\label{lem:tilt}
Suppose \(0\le H\le M\), \(\E H>0\), and let
\(h=\E(H\mid\text{fiber})\). One can transform \(U_h\) into \(U_H\)
or vice versa by rearranging only the full blocks. In either
direction the expected number of flips is at most
\begin{equation}\label{eq:tilt}
          3B\frac{\E[(H-h)_+]}{\E H}
               \le 3B\frac{\sqrt{\E[(H-h)^2]}}{\E H},
            \qquad x_+=\max(x,0).
\end{equation}
The expected number of auxiliary block orders sampled is at most
\(M/\E H\), counting zero samples when the word is kept.
\end{lemma}

\begin{proof}
We use maximal coupling within each fiber
(cf.~\cite[Proposition 4.7]{LP}). Fix a fiber \(\mathcal F\) and write \(h\)
for the common value of \(h(w)\) on \(\mathcal F\). Both laws assign it mass
\[
                       U_h(\mathcal F)=U_H(\mathcal F)=U(\mathcal F)\frac{h}{\E H}.
\]
Thus we need only consider \(h>0\). Within \(\mathcal F\) the two densities
relative to the uniform law on \(\mathcal F\) are \(1\) and \(H/h\).

To go from \(U_h\) to \(U_H\), keep \(w\) with probability
\(\min(1,H(w)/h)\). This supplies the part of the density common
to both laws. The missing density is
\[
                 \frac{H}{h}-\min(1,H/h)=\frac{(H-h)_+}{h}.
\]
If a replacement is needed, propose independent uniform words \(v\)
in \(\mathcal F\), accepting each with probability \((H(v)-h)_+/M\).
The first accepted word has density proportional to the missing
part. Only this last rearrangement is performed on the stack.

In reverse, keep \(w\) with probability \(\min(1,h/H(w))\), which
is defined almost surely under \(U_H\). The retained density is again
\(\min(1,H/h)\). The missing density is now \((h-H)_+/h\), so accept
each uniform proposal with probability \((h-H(v))_+/M\).

In either direction the probability of replacement in \(\mathcal F\) is
\(u/h\), where
\[
       u=\E[(H-h)_+\mid \mathcal F]=\E[(h-H)_+\mid \mathcal F].
\]
If \(u=0\) there is no replacement. Otherwise each proposal succeeds
with probability \(u/M\), so the expected number of proposals in
\(\mathcal F\) is \((u/h)(M/u)=M/h\). Averaging over fibers cancels the
factor \(1/h\) in each estimate. The overall probability of replacement
is \(\E[(H-h)_+]/\E H\), and the expected number of proposals is at
most \(M/\E H\). Each replacement costs at most \(3B\) flips.
Cauchy--Schwarz gives the second inequality in~\eqref{eq:tilt}.
\end{proof}

In both applications we can compute \(h\) directly. The algorithm
evaluates \(H\) on individual proposals and never enumerates a fiber.

\section{Mean distance}\label{sec:mean}

We prove Theorem~\ref{thm:mean} independently of the diameter bound.
We use the flip operation, the projection rule~\eqref{eq:projection}
and Lemma~\ref{lem:tilt}. Recall that \(D_n=d(W_n,I_n)\), where
\(W_n\) is a uniform signed word of length \(n\).

The lower bound counts words reachable from \(I_n\) in a given
number of flips. The upper bound rests on a simple calculation.
If one extra flip lets us merge \(r\) pairs in the next \(r\) flips,
we spend \(1+1/r\) flips per merger. Taking \(r\) close to
\(\log_2 n\) would give the desired second term.

Cibulka~\cite[Section 7]{C} proposed trying all first flips and
taking one that permits a long run of greedy moves. His experiment
allows cyclic adjacency between \(1\) and \(n\). We use the linear
target and require the new boundary of the first flip to survive
the run. The difficulty is that choosing a successful first flip
can bias the distribution of the smaller stack. We show how to
obtain a uniformly chosen \emph{pair} of a word and a successful
first flip at small expected cost. After the greedy moves the
smaller word is then exactly uniform, so the argument can be repeated.

\subsection{Lower bound by counting records}

Write \(L=\log_2 n\). For a signed word \(w\), the number of internal
adjacencies it shares with \(I_n\) is
\[
       A(w)=\#\{1\le i<n:w_{i+1}=w_i+1\}.
\]
For each \(i\), exactly \(2(n-1)\) of the \(4n(n-1)\) possible
ordered signed pairs at \(i,i+1\) satisfy the condition. Hence
\(\E A(W_n)=(n-1)/(2n)<1/2\). Set
\[
       b=\lceil n/L^2\rceil,\qquad
       a=\left\lfloor n+\frac nL-\frac{4n\log_2 L}{L^2}
                \right\rfloor .
\]
By Markov's inequality \(\Pr(A(W_n)>b)\le 1/(2b)\).
It remains to count words with at most \(b\) target adjacencies
reachable in at most \(a\) flips.

We use Cibulka's counting argument~\cite[Theorem~5]{C}.
Start from \(I_n\) and pad the sequence to
length \(a\) with identity steps. A \emph{record} occurs whenever
\(A\) reaches a new minimum. Only the adjacency at the cut can
change, so each record lowers the minimum by one. Starting at
\(A(I_n)=n-1\), we need at least \(n-1-b\) records. Just before
record \(i\), there are \(n-i\) target adjacencies. The flip must
cut one of these, and that choice determines its length.

Let \(q=a-(n-1-b)\). Choose the positions of the first \(n-1-b\)
records and the adjacency cut at each. At the remaining \(q\)
steps allow any flip or the identity. The number of possible
outputs is at most
\[
     \binom aq \prod_{i=1}^{n-1-b}(n-i)\,(n+1)^q
        = \binom aq\frac{(n-1)!}{b!}(n+1)^q .
\]
The binomial factor matters for the error term. Since
\(\binom aq(q/a)^q\le (1+q/a)^a\le e^q\) and \(a/q=O(L)\),
\[
\begin{aligned}
 \log_2\!\left(\binom aq(n+1)^q\right)
 &\le q\bigl(L+\log_2 L+O(1)\bigr)\\
 &= n-\frac{3n\log_2 L}{L}+O(n/L)
 \le n-\frac{2n\log_2 L}{L}
\end{aligned}
\]
for large \(n\). Here we used
\(q=n/L-4n\log_2 L/L^2+O(n/L^2)\).
Dividing the count by \(2^n n!\) and adding the exceptional probability
gives
\begin{equation}\label{eq:lowermean}
   \Pr(D_n\le a)\le\frac{1}{2b}
        +\frac{\binom aq(n+1)^q}{2^n n\,b!}
   \le\frac{1}{2b}+2^{-2n\log_2 L/L}.
\end{equation}
The bound in~\eqref{eq:lowermean} is \(O(L^2/n)\). Hence
\[
 \E D_n\ge a\Pr(D_n>a)\ge a-O(L^2)
              =n+n/L-O(n\log L/L^2).
\]

\subsection{Greedy moves and uniformity after contraction}\label{sec:renew}

Let \(w=(w_1,\ldots,w_m)\) have target order \(1,\ldots,m\).
For a signed entry \(x\), label its upper and lower ends \(x\) and
\(-x\), respectively. These labels stay with the physical ends.
The target pairs are \(\{-i,i+1\}\) for \(1\le i<m\), so the
target mate of an end \(x\) is \(1-x\) when it exists.

A \emph{greedy move} is possible precisely when \(w_j=1-w_1\)
for some \(2\le j\le m\). The flip
\[
    (w_1,\ldots,w_{j-1},1-w_1,\ldots)
       \xrightarrow{\,f_{j-1}\,}
    (-w_{j-1},\ldots,-w_1,1-w_1,\ldots)
\]
brings the entries \((-w_1,1-w_1)\) together, creating the target
adjacency \(\{w_1,1-w_1\}\). Contract just this pair of items,
reading \((i,i+1)\) as positive and \((-(i+1),-i)\) as negative,
and renumber in target order. The move is forced whenever it exists.
Other target adjacencies remain uncontracted and may be cut later.

Fix \(1\le r\le m-2\). A \emph{pivot} is an initial flip of length
\(1\le i<m\), without contraction. It is \emph{successful} if \(r\)
greedy moves can follow without cutting the adjacency made by the
pivot. Call \((w,i)\) a \emph{successful pair} if the pivot of
length \(i\) succeeds on \(w\). Let \(S_r(w)\) count these pivots.
Write \((x)_j=x(x-1)\cdots(x-j+1)\) for the falling factorial.

\begin{lemma}\label{lem:renew}
For a uniform signed word \(W_m\),
\begin{equation}\label{eq:mu}
                  \E S_r(W_m)=\frac{(m-r)(m-r-1)}{m2^r}.
\end{equation}
A uniformly chosen successful pair \((w,i)\) gives a uniform signed
word of length \(m-r\) after the pivot and the \(r\) greedy moves.
\end{lemma}

\begin{proof}
Fix the final word and undo the greedy moves in reverse order.
To undo a move from size \(j\) to \(j-1\), choose any of the \(j-1\)
items to expand. Replace its occurrence by the corresponding signed
pair and flip the prefix ending at the first member of that pair.
The next greedy move must reverse this flip and contract that pair.
Thus all \(j-1\) choices work. Different expansion histories give
different words just after the pivot, since all forward moves are forced.

There are therefore \((m-1)_r\) possible words just after the pivot.
Of the \(m-1\) internal boundaries of each such word, the greedy
moves cut exactly \(r\) distinct ones. Indeed each new boundary they
make is immediately contracted. Any of the \(m-1-r\) surviving
boundaries can be the one made by the pivot. Undo it by flipping
the prefix above that boundary. Every choice gives a different pair
\((w,i)\), and every successful pair arises this way.

Each final word thus has the same number of preimages, which proves
uniformity. Dividing the total number of successful pairs by the number
of starting words gives
\[
       \E S_r(W_m)
       =\frac{2^{m-r}(m-r)!\,(m-1)_r(m-1-r)}{2^m m!}
       =\frac{(m-r)(m-r-1)}{m2^r}.\qedhere
\]
\end{proof}

This proof also samples a uniform successful pair directly. Start
from a uniform word of size \(m-r\), choose each expansion uniformly,
then choose a uniform surviving boundary to undo the pivot. We will
use this construction for an auxiliary sample.

Our task is to produce such a pair from the given stack at small
expected flip cost. Its required word distribution is \(U_{S_r}\),
since \(w\) occurs in \(S_r(w)\) pairs. We first count paths that
recognize successful pivots, then use these counts to reweight the
given word.

\subsection{Counting paths in distinct blocks}\label{sec:separate}

Put \(k=r+1\). A path records the pivot and the \(r\) greedy moves
using only cuts of the \emph{original} word. At the cut after \(w_i\)
the upper slot is \(-w_i\) and the lower slot is \(w_{i+1}\).
Choose a starting cut and designate one slot as its output.
Follow the target mate of this
output to the next cut. That mate is the input there, and the other
slot is the new output. Continue until \(k\) cuts have been visited.
The trace fails at a missing mate, an end incident to no cut, or a
repeated cut. Call a completed list a \emph{path}.

The path \emph{works} if at each visit its output is the upper slot
in the current stack. At that visit flip the prefix ending at the
output. To apply~\eqref{eq:projection}, give the two slots of each
chosen cut opposite local labels, independently of their physical
end labels. Each visit deletes its cut and reverses the
order and orientations of the preceding unvisited cuts. Thus for any
fixed ordered list of distinct cuts, exactly one assignment of output
sides permits the visits. Whether the slots have the required target
mates is a separate condition on the labels.

\subhead{Why working paths correspond to successful pivots}
Keep the original physical names of the ends during renumbering.
Each contracted item is an interval of the target in one of its two
orientations. Its exposed ends are the original outer ends of that
interval. Contracting a target edge removes its two ends from the
matching and leaves every other matched pair intact.

Just after the pivot, the internal boundaries are the unvisited
original cuts and the pivot adjacency. Each greedy move in a
successful run cuts an unvisited original boundary and contracts
the contact it makes. Just before each greedy move, the
output of the preceding visit is on top. Its mate forces the next input. Conversely, along a working path
the input at each visit after the first is that mate, just below
the prefix to be flipped. Hence the greedy move is available and
the pivot adjacency survives. This proves the correspondence, even
when two cuts in the path are neighbors in the original word.

\subhead{Paths in separate blocks}
Choose \(B\ge k\) with \(s=\lfloor m/B\rfloor\ge2\). Divide the
word into \(B\) full blocks of length \(s\) and a possibly empty
tail. A path is \emph{separated} if its cuts lie strictly inside
distinct full blocks. For each word count
\[
\begin{aligned}
 T(w)&=\#\{\text{separated paths, allowing either initial output}\},\\
 H(w)&=\#\{\text{separated paths that work}\}.
\end{aligned}
\]
In particular \(H(w)\le S_r(w)\le m-1\).

Within a fiber \(T\) is constant. Rearranging whole blocks preserves
their internal cuts and the physical ends defining each separated
path. Now fix a path and the order of the blocks. Turning a block
over may move the position of its cut, but preserves its rank among
the chosen cuts because each block contains at most one of them.
The order of subsequent cuts under~\eqref{eq:projection} is independent
of the slot orientations. Each of the \(k\) blocks must therefore
have one specified initial orientation for the path to work.
Under a uniform rearrangement these orientations are independent
and fair. Summing over paths gives
\begin{equation}\label{eq:fiber}
                     h=\E(H\mid\text{fiber})=2^{-k}T .
\end{equation}

\begin{example}
In Figure~\ref{fig:mean} the path visits the original cuts after
positions \(5,1,3\), with outputs \(-6,-3,-2\). The mates of the
first two outputs are \(7,4\), and the successive flip lengths are
\(5,4,2\). The path and its reverse give \(T=2\), but only the
displayed direction works. Thus \(H=1\) and \(h=2^{-3}\cdot2=1/4\).
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.02cm,y=.85cm,
  lab/.style={font=\small,anchor=east,text=slate},
  comment/.style={font=\small,anchor=west}]
\foreach \y/\len in {0/5,-1/4,-2/2} {
    \fill[deep!8] (0,\y-.35) rectangle (\len,\y+.35);
    \draw[deep,line width=1.1pt] (\len,\y-.35)--(\len,\y+.35);
}
\foreach \y in {0,-1,-2,-3} {
   \draw[mist] (0,\y-.35) rectangle (8,\y+.35);
}
\foreach \i in {0,2,4,6} {
   \draw[slate,line width=.65pt] (\i+.09,.47)--(\i+.09,.55)
       --(\i+1.91,.55)--(\i+1.91,.47);
}
\node[lab] at (-.15,0) {Start};
\node[lab] at (-.15,-1) {Flip \(5\)};
\node[lab] at (-.15,-2) {Flip \(4\)};
\node[lab] at (-.15,-3) {Flip \(2\)};
\foreach \x/\a/\b/\c/\d in {
  .5/-7/-6/-3/-2,1.5/-3/-4/2/3,2.5/2/-2/4/4,3.5/4/3/6/6,
  4.5/6/7/7/7,5.5/8/8/8/8,6.5/1/1/1/1,7.5/5/5/5/5} {
  \node at (\x,0) {\(\a\)};
  \node at (\x,-1) {\(\b\)};
  \node at (\x,-2) {\(\c\)};
  \node at (\x,-3) {\(\d\)};
}
\draw[fire,line width=1.1pt,dashed] (4.34,-1.26)--(5.66,-1.26);
\draw[sea,line width=1.1pt] (3.34,-2.26)--(4.66,-2.26);
\draw[sea,line width=1.1pt] (1.34,-3.26)--(2.66,-3.26)
                            (3.34,-3.26)--(4.66,-3.26);
\node[comment,slate] at (8.12,0) {Four full blocks};
\node[comment,fire] at (8.12,-1) {Pivot makes \((7,8)\)};
\node[comment,sea] at (8.12,-2) {Merge \((6,7)\)};
\node[comment,sea] at (8.12,-3) {Merge \((3,4)\)};
\end{tikzpicture}
\caption{A separated working path with \(r=2\). Shading shows the next
prefix. We display the original labels throughout. The two greedy
moves contract the underlined pairs. The adjacency made by the pivot,
shown dashed, stays uncontracted. The reduced word is
\((-2,3,5,6,1,4)\).}
\label{fig:mean}
\end{figure}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:moment}
For a uniform signed word of size \(m\),
\begin{equation}\label{eq:meanT}
          \E T=\frac{2(B)_k(s-1)^k}{(m)_r},\qquad
          \E H=2^{-k}\E T .
\end{equation}
If \(k^2\le m/4\), then
\begin{equation}\label{eq:varH}
                 \operatorname{Var} H=O(k^2\E H).
\end{equation}
\end{lemma}

\begin{proof}
There are \((B)_k(s-1)^k\) ordered lists of cut positions, with
\(2k\) distinct incident item positions. Fix a list and one of the
\(2^k\) assignments of outputs. Regard all \(m\) positions as items
with fixed ends. Reading \(i\,\sgn(w_i)\) in increasing
order of \(|w_i|\) gives their signed order along the target.
This is a bijection, so the order is uniform.

The \(r\) required contacts prescribe pairs of ends on \(2r\)
distinct items. Contract these pairs in the target. Each contracted
pair has two orientations, so the probability of all contacts is
\[
            p_r=\frac{2^{m-r}(m-r)!}{2^m m!}
                =\frac{1}{2^r(m)_r}.
\]
All \(2^k\) assignments contribute to \(T\), and only the unique
legal assignment contributes to \(H\). Multiplying by the number
of lists and using \(k=r+1\) proves~\eqref{eq:meanT}.

For the second moment, expand \(H^2\) over ordered pairs of lists.
If their item positions are disjoint, the joint probability is
\(p_{2r}\) by the same count. Since \(k^2\le m/4\),
\[
           \frac{p_{2r}}{p_r^2}
           =\prod_{i=0}^{r-1}\left(1+\frac{r}{m-r-i}\right)
           \le \exp\!\left(\frac{r^2}{m-2r+1}\right)
           =1+O(r^2/m).
\]

For intersecting pairs, fix the word first. At most \(4k\) paths
use a given item position. There are at most two incident cuts, two
choices of output and \(k\) possible places for this cut in the path.
The matching determines the rest of the path in both directions.
Each working separated path uses \(2k\) item positions, so at most
\(2k\cdot4kH\) ordered pairs of such paths intersect. Taking expectations
and bounding the number of disjoint pairs of lists by the square of
the total number of lists gives
\[
\begin{aligned}
   \E H^2 &\le 8k^2\E H+\bigl((B)_k(s-1)^k\bigr)^2p_{2r},\\
   \operatorname{Var}H
   &\le 8k^2\E H+\left(\frac{p_{2r}}{p_r^2}-1\right)(\E H)^2
     =O(k^2\E H),
\end{aligned}
\]
where the last step uses \(\E H\le m\).
\end{proof}

There are two ways to sample a path. On a uniform word, a uniform
initial cut and a fair choice of output give a separated path with
probability \(\theta=\E T/[2(m-1)]\). In a uniform successful pair,
the probability of separation is \(\E H/\E S_r\). By
\eqref{eq:mu} and~\eqref{eq:meanT},
\begin{equation}\label{eq:theta}
 \frac{\E H}{\E S_r}
 =\theta\frac{m(m-1)}{(m-r)(m-r-1)}\ge\theta,\qquad
 1-\theta=O(k^2/B+kB/m).
\end{equation}
Indeed, since \(B(s-1)\ge m-2B\),
\[
 \theta=\frac{(B)_k(s-1)^k}{(m-1)(m)_r}
 \ge\frac{(B)_k}{B^k}\left(1-\frac{2B}{m}\right)^k
 \ge 1-\frac{\binom{k}{2}}{B}-\frac{2kB}{m}.
\]

\subsection{Correcting the distribution}

We now transform a uniform input word into the first coordinate
of a uniform successful pair and select its pivot. Only flips
performed on the input count toward the distance.

\subhead{Conditioning on a trace}
To condition a uniform word on \(q\) prescribed signed entries at
distinct positions with distinct absolute labels, impose one entry
at a time. Swap its label into position and give it the prescribed
sign, preserving the sign of any displaced label. If the desired label
is already in place, correct only its sign. The unrestricted labels
remain uniformly ordered with independent fair signs.

Conversely, release the constraints one at a time. Give the released
entry a fresh fair sign and swap it, without changing signs, with
the entry at a uniformly chosen free position, possibly its own.
This restores uniformity on the free positions. Both procedures
take \(O(q)\) flips by Section~\ref{sec:tilt}.

For any starting cut and output, a path trace, successful or failed,
requires at most \(2k\) signed entries. Record the two entries at the
first cut. To find the next input, locate the absolute label of the
mate and record its position and sign, then record the neighboring
entry at the indicated cut if needed. Each label occurs once, so
every completion of the recorded entries reproduces the same trace.
The record also determines separation and legality. We can continue
the trace after separation fails to test whether the path works.
For a fixed start and a trace with \(q\) distinct recorded positions,
the \(2^{m-q}(m-q)!\) completions are therefore equally likely
under the uniform law.

\begin{lemma}\label{lem:couple}
Suppose \(k^2\le m/4\) and \(\theta\ge1/2\). Starting from a uniform
signed word of length \(m\), one can obtain a uniform successful pair
at expected cost
\begin{equation}\label{eq:costmean}
           O\!\left(k(1-\theta)+\frac{Bk}{\sqrt{\E H}}\right)
\end{equation}
flips before the pivot.
\end{lemma}

\begin{proof}
Using fresh randomness independent of the input, generate an
auxiliary uniform successful pair by the inverse construction of
Lemma~\ref{lem:renew}. We first use it to decide whether the output
pair should be separated. The two cases have exactly the required
probabilities.

\subhead{If the auxiliary path is not separated}
Keep only its pivot and its trace, taking the upper slot at the
pivot cut as output. Impose the recorded entries on the input and
use the recorded pivot. Given this pivot and trace, every completion
gives a successful pair of the same type. All completions were
equally likely in the auxiliary sample and are equally likely after
imposing the trace. This case costs \(O(k)\) flips.

\subhead{If the auxiliary path is separated}
Discard the auxiliary pair. To obtain \(U_H\), first sample from
\(U_T\). Recall that \(T\) counts all separated paths, including those
that do not work.

Choose a cut uniformly and choose either slot as output with equal
probability. Trace the path. If it fails or is not separated, release
the recorded entries with fresh randomness and try again. Given the
previous failed traces and their starting choices, the word is uniform
at the next trial. This follows by induction, averaging over the
random choices used to release each trace. Each trial therefore
succeeds with probability \(\theta\).

At the first success, forget the starting choice. Exactly \(T(w)\)
of the \(2(m-1)\) starts on \(w\) pass the test, so the probability
of obtaining \(w\) is
\[
        \frac{U(w)T(w)}{2(m-1)\theta}=U_T(w).
\]
The expected cost of releasing failed traces is
\(O(k(1-\theta)/\theta)\) flips.

By~\eqref{eq:fiber}, \(U_T=U_h\). Apply Lemma~\ref{lem:tilt} with
\(M=m\) to obtain \(U_H\). The conditional mean minimizes squared
error, so by~\eqref{eq:varH} the expected cost is bounded by
\[
     3B\frac{\sqrt{\E[(H-h)^2]}}{\E H}
       \le 3B\frac{\sqrt{\operatorname{Var} H}}{\E H}
       = O\!\left(\frac{Bk}{\sqrt{\E H}}\right).
\] Choose uniformly among the \(H(w)\) working
separated paths of the resulting word. Each such pair has the same
probability \(U_H(w)/H(w)=U(w)/\E H\), as required.

Weighting the costs by the two branch probabilities gives
\[
 O\!\left(
  \left(1-\frac{\E H}{\E S_r}\right)k
   +\frac{\E H}{\E S_r}
    \left(\frac{k(1-\theta)}{\theta}+\frac{Bk}{\sqrt{\E H}}\right)
 \right).
\]
Since \(\E H/\E S_r\ge\theta\ge1/2\), this proves~\eqref{eq:costmean}.
\end{proof}

\subsection{Iteration and running time}

\begin{proof}[Proof of Theorem~\ref{thm:mean}, upper bound]
Sort directly if \(n=1\). Otherwise put \(L=\log_2 n\) and start
at \(m=n\). While \(m>n/\lfloor L\rfloor^2\), set
\[
       \ell_m=\lfloor\log_2 m\rfloor,\qquad
       B=\ell_m^4,\qquad r=\ell_m-12\lceil\log_2\ell_m\rceil,\qquad k=r+1 .
\]
Check the following conditions in order, stopping at the first failure.
\[
 1\le r\le m-2,\quad B\ge k,\quad s=\lfloor m/B\rfloor\ge2,\quad
 k^2\le m/4,\quad \theta\ge1/2.
\]
If all hold, apply Lemma~\ref{lem:couple}, perform the pivot and
the \(r\) greedy moves, and repeat at size \(m-r\). When the loop
ends, finish by the elementary procedure of Section~\ref{sec:tilt}.

For large \(m\) all checks pass. Indeed \(r\sim\ell_m\) and
\(2^r\le m/\ell_m^{12}\), so by
\eqref{eq:mu} and~\eqref{eq:theta},
\[
       1-\theta=O(\ell_m^{-2}),\qquad
       \E H\ge\theta\,\E S_r=\Omega(\ell_m^{12}).
\]
Both terms in Lemma~\ref{lem:couple} are therefore \(O(1/\ell_m)\).
Including the pivot and greedy moves, we spend \(r+1+O(1/\ell_m)\) flips in
expectation and obtain a uniform word of length \(m-r\) by
Lemma~\ref{lem:renew}. Each new stage uses only this signed order
and fresh randomness. The sizes of its items may depend on earlier
stages, but every flip of whole items lifts to one flip of the
original stack.

Since \(n/\lfloor L\rfloor^2\to\infty\), for large \(n\) all checks
pass down to the cutoff. Throughout these stages
\[
     \ell_m\ge L-2\log_2 L-O(1),\qquad
     r\ge L-14\log_2 L-O(1).
\]
Each stage removes \(r\) items. The greedy moves cost at most \(n\)
flips in total. The expected number of flips spent on pivots and
corrections is at most
\[
      \frac{n}{L-14\log_2 L-O(1)}
               \bigl(1+O(1/L)\bigr)
        =\frac nL+O\!\left(\frac{n\log L}{L^2}\right).
\]
Finishing the sort costs \(O(n/L^2)\) additional flips.

For the running time, the auxiliary sample takes \(r\) expansions
and one choice of a surviving boundary. In the separated case we
need \(1/\theta\) trials on average to obtain \(U_T\), then at most
\(m/\E H\) proposals on average by Lemma~\ref{lem:tilt}. To evaluate
\(T,H\), trace all \(2(m-1)\) starts. With an index giving the
position of each label, tracing and projection take \(O(k^2)\)
operations per start. Generate uniform signed orders by drawing
items without replacement and assigning independent fair signs.
Each elementary draw uses probabilities that are ratios of integers
with \(O((\log m)^2)\) bits. Exact sampling by rejection from fair
bits takes expected polynomial time.

Averaging over the uniform input and the random choices, the expected
running time is \(O(n^c)\) for some fixed integer \(c\). Generate the
sequence before executing it. If the computation
exceeds \(n^{c+3}\) steps, sort the original input by the elementary
\(3n\)-flip procedure. This ensures polynomial running time on every
input. By Markov's inequality the probability of this fallback is
\(O(n^{-3})\), so it increases the mean cost by at most \(O(n^{-2})\)
flips.
\end{proof}

\subsection{Concentration}

The bound on the cost of a signed exchange gives, for every \(u>0\),
\begin{equation}\label{eq:concentration}
             \Pr\bigl(|D_n-\E D_n|\ge u\bigr)
                   \le 2\exp\!\left(-\frac{u^2}{288n}\right).
\end{equation}
Reveal the entries of \(W_n\) in order and let
\(M_j=\E(D_n\mid W_{n,1},\ldots,W_{n,j})\), so \(M_0=\E D_n\)
and \(M_n=D_n\). For two possible next entries \(x,y\), couple the
completions by the signed relabelling that swaps \(x,y\) and
also swaps \(-x,-y\). If \(x=-y\), change just that sign.
The revealed prefix is fixed and the coupled words differ by at
most twelve flips by Section~\ref{sec:tilt}. The triangle inequality
therefore bounds the difference of the two conditional means by twelve.

Given the first \(j-1\) entries, \(Z=M_j-M_{j-1}\) has mean zero
and lies in \([-12,12]\). Convexity between the endpoints gives
\[
 \E(e^{sZ}\mid W_{n,1},\ldots,W_{n,j-1})
     \le\cosh(12s)\le e^{72s^2},
\]
where the last inequality follows by comparing power series.
Iterating gives \(\E e^{s(D_n-\E D_n)}\le e^{72ns^2}\).
Markov's inequality with \(s=\pm u/(144n)\) gives the two tails
in~\eqref{eq:concentration}. Integrating yields
\(\E|D_n-\E D_n|=O(\sqrt n)\). Combining this with~\eqref{eq:mainmean} gives
\[
              \E\left|D_n-n-\frac nL\right|
                      =O\!\left(\frac{n\log L}{L^2}\right),
                  \qquad L=\log_2 n .
\]
In particular \((D_n-n)L/n\) tends to one in probability.

For a uniform \emph{unsigned} stack, assign independent fair signs,
run the algorithm and then forget the signs. This gives the same
upper estimate for the mean. Each internal position has probability
\(2/n\) of an unsigned target adjacency, so their expected number
is less than two. A flip creates at most one, giving the lower
bound \(n-O(1)\).

\section{The cost of prescribing the visits}\label{sec:limit}

The diameter proof prescribes the visits before arranging the pieces.
How much can we save by using fewer, longer rows?

Fix an ordered list of \(m\) two-item pieces. At the internal cut
of each piece designate one slot as output. Fix \(r\) rows visiting
these cuts once each. Now orient the pieces independently and
uniformly. After seeing the orientations, we may permute the rows
and insert extra flips that preserve all unvisited cuts.

\begin{proposition}\label{prop:barrier}
The probability that all the prescribed visits are possible with
at most \(q\) extra flips is bounded by
\[
                2^{-m}r!\binom{m+q}{q}(2m+1)^q .
\]
In particular, fix \(0<\alpha<1\) and \(0<\delta<1-\alpha\).
If \(r\le\alpha m/\log_2 m\), the probability of success with at most
\((1-\alpha-\delta)m/\log_2 m\) extra flips tends to zero.
\end{proposition}

\begin{proof}
Pad the list of extra flips with identities so that it has length
\(q\). Record three choices.
\[
\begin{array}{@{}lr@{}}
  \text{Order of the rows} & r!\\
  \text{Positions of the extra flips among all steps} & \binom{m+q}{q}\\
  \text{Lengths of the extra flips, allowing length zero} & (2m+1)^q
\end{array}
\]
For a fixed record we can track the positions of all unvisited cuts
without knowing the orientations. At each prescribed visit the cut
position determines the prefix length. Thus the record determines
the parity of the number of times each piece turns over before its
visit. The designated output must then come first, which fixes the
initial orientation of that piece. Each record accounts for at most
one of the \(2^m\) equally likely initial orientations. This proves
the probability bound.

Now set \(q=\lfloor(1-\alpha-\delta)m/\log_2 m\rfloor\). For large
\(m\),
\[
\begin{aligned}
   \log_2(r!) &\le r\log_2 m\le \alpha m,\\
   \log_2\binom{m+q}{q}
       &\le q\log_2\!\frac{e(m+q)}{q}
        =O\!\left(\frac{m\log\log m}{\log m}\right),\\
   q\log_2(2m+1)&\le(1-\alpha-\delta)m+o(m).
\end{aligned}
\]
The probability is therefore at most \(2^{-\delta m+o(m)}\).
\end{proof}

Even \(\lfloor m/(2\log_2 m)\rfloor\) nearly equal rows can therefore
require \(\Omega(m/\log m)\) extra flips. For unrestricted sorting the
plan may depend on the signs. Whether \(G(n)-3n/2\) is bounded remains open.

\appendix

\section{Joining the fixed schedules}\label{app:joining}

We prove Lemma~\ref{lem:joining}. The two schedules already prescribe the
same paths of adjacencies \(E\cup F\). There may be too many paths
to reorder cheaply. We will join rows by matching their free
ends as in~\cite[Sections~5.2--5.3]{QSW}. Joining two rows in each schedule at the same pair of ends
saves a row on each side and creates one more common adjacency. Some matches can interfere with later visits, so we must
control which matches to keep.

We first state the result used to execute the resulting schedules.
Appendix~\ref{app:execute} proves it. A row of either schedule
\emph{before} we add any joins will be called an original row.

\begin{proposition}[Execution of classes]\label{prop:execute}
Consider a schedule on \(N\) items with \(R_0\) working rows of at
most \(t\) visits each, grouped in at most \(t^{27}\) classes.
Suppose each row is given as a concatenation of working rows on
disjoint pieces, with at most four entries in bands of length at least
two in each constituent. Assume~\eqref{eq:size}. Starting from a uniform signed arrangement
of the initial pieces, one can perform the schedule at a cost of one
flip per visit and at most \(15R_0+N/t\) further flips in expectation.
These further flips end between current pieces or at the bottom.
The expected running time is polynomial.
\end{proposition}

\subsection{Matching the free ends}

We begin the proof of Lemma~\ref{lem:joining}. Keep \(N\) fixed
at the number of items before either side contracts its retained edges.
Contract these edges separately on each side. For each side we measure distances on the resulting items,
whose ends retain their original identities. Put
\[
                         K=t^{15},\qquad S=t^{24}.
\]
For the estimates below, \(\log_2 t\le 0.53t\) for \(t\ge3\)
by monotonicity of \((\log t)/t\). Thus, for example,
\(t^{55}\le 2^{30t}\) and \(t^{79}\le2^{42t}\), while
\(\sqrt N\ge2^{64t}\).

\subhead{Subrounds}
Independently for every row on each side, choose a uniform subround
in \(\{1,\ldots,K\}\) within its round. This refines the cells of
Section~\ref{sec:rows} by the two subround numbers. Write \(\Delta'\) for
the refined imbalance. We claim
\begin{equation}\label{eq:refine}
                   \E \Delta'\le \Delta+N/t .
\end{equation}
Each end marked on both sides receives two independent subround
numbers. Thus each refined sign sum has mean \(1/K^2\) times the
corresponding old sum. In a given sum two end contributions are independent unless they
share an original row on one side. Each end has at most two such
partners since a row has two free ends. There are at most \(2N\)
ends and the absolute covariances are at most one. Thus any refined sum has variance at most \(2N(1+2)=6N\).
Summing the absolute means over the \(K^2\) subdivisions of an old
sum recovers its absolute value. There are at most
\((t^{12}K)^2=t^{54}\) refined cells. Summing the deviations for
both sides gives
\[
               \E \Delta'\le \Delta+2t^{54}\sqrt{6N}\le \Delta+N/t
\]
by~\eqref{eq:size}.

\subhead{Matching ends}
In each refined cell pair opposite sign vectors, \(++\) with \(--\)
and \(+-\) with \(-+\). For each such pair of types, if the smaller
count is less than \(S\), make no matches. Otherwise match the smaller
set into the larger by a uniform injection. All matchings are independent
given the assignments to subrounds. Each matched pair of ends gives one
\emph{join} on both sides. Denote the set of joins by \(\mathcal T\).

On the original \(N\) items the edges \(E\cup F\) form
\(h=N-|E|-|F|\) paths. A join uses two of their ends.
Thus \(2D\) ends remain unmatched, where \(D=h-|\mathcal T|\). At most
\(4\lambda\) ends lack a mark on one or both sides.

Within a refined cell let \(n_{++},n_{+-},n_{-+},n_{--}\) count the
four types. The sign sums in that cell satisfy
\[
      n_{++}-n_{--}=\tfrac12(S_P+S_Q),\qquad
      n_{+-}-n_{-+}=\tfrac12(S_P-S_Q).
\]
Matching as many opposite pairs as possible would therefore leave
\(\tfrac12(|S_P+S_Q|+|S_P-S_Q|)\le |S_P|+|S_Q|\) unmatched ends.
Skipping both small matchings costs at most \(4S\) more ends per
cell. Thus \(2D\le 4\lambda+\Delta'+4S t^{54}\), and~\eqref{eq:refine}
and~\eqref{eq:size} give
\begin{equation}\label{eq:T}
           D\le 2\lambda+\Delta'/2+2S t^{54},\qquad
           \E D\le 2\lambda+\Delta/2+N/t .
\end{equation}

On each side a join goes from the last output of one row to the
first input of a row in the same subround. These arrows form directed paths and cycles of rows.
Let \(c\) count the cycles on both sides, including loops. Then
\begin{equation}\label{eq:cycles}
                              \E c\le N/t .
\end{equation}
Indeed reveal each injection one pair at a time, taking the next end
in the smaller set in a fixed order. On either side at most one
partner would close a directed cycle, the other free end of the
current directed path. The expected number of closures on each side
per injection is at most \(\sum_{j=1}^N 1/j\le1+\log N\), by
summing the reciprocals of the remaining numbers of choices. With
two sides and at most two injections per cell, this gives
\(\E c\le 4t^{54}(1+\log N)\le N/t\).

\subsection{Keeping rows disjoint and preserving their tests}

\subhead{The graph before a subround}
Fix one side. For each subround in chronological order let \(\Gamma\)
be the graph consisting of
\begin{itemize}
\item the contacts and joins of strictly earlier subrounds, and
\item the cuts of this and all later subrounds.
\end{itemize}
Subrounds of earlier rounds are included among the earlier subrounds.
Use all proposed joins for this definition, even when a cycle will be
opened later. Each cut slot occurs in one row and contributes to at most
one edge in this graph. The maximum degree is therefore two. Cycles
and parallel edges cause no problem. Let the \emph{support} of a row
be the vertices incident with its cuts. It has at most \(2t\) vertices.

We will delete some original rows. A deleted row contributes neither
its cuts nor its contacts, and we remove its incident joins on this
side. The two sides can have different deletions. Removing edges can only destroy paths. This lets us test
the random graph before deciding which joins to keep.

\subhead{Three reasons to delete a row}
For each original row \(R\) use the graph just before its subround.
The first test separates different rows. The second protects the
test of \(R\) itself. The third bounds the lengths of the paths
we must consider. We bound each failure probability by \(1/(3t)\),
in addition to the initial sampling probability in the third test.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Nearby rows.} Delete \(R\) if another row of the
same subround has support
within distance \(\ell\) of its support.

Condition on the subround \(j\) of \(R\), all assignments on the other
side, the assignments in earlier rounds on this side and the membership
of all earlier subrounds of this round. Reveal their matchings. This
determines \(\Gamma\). In particular every injection used here has both of
its ends in an earlier subround on this side. No information about the
remaining assignments is needed to choose it. Each remaining row of
this round other than \(R\) still has uniform subround in
\(\{j,\ldots,K\}\).

The ball of radius \(\ell\) about the support has size at most
\(2t(2\ell+1)\le 50t^4\), since the graph has maximum degree two.
Each vertex belongs to at most two supports. Averaging the union
bound \(100t^4/(K-j+1)\) over \(j\) gives probability at most
\[
   \frac1K\sum_{j=1}^K\frac{100t^4}{K-j+1}
       \le \frac{100t^4(1+\log K)}{K}\le \frac1{3t}.
\]

\item \textbf{New links within a row.} Temporarily remove the cuts
of \(R\) from \(\Gamma\).
Delete \(R\) if a simple path of length at most \(\ell\) using a
join connects two vertices of its support in this graph.

Condition on all assignments on both sides, leaving the matchings
unexposed. In \(\Gamma\) with the cuts of \(R\) and \emph{all} joins
omitted, the ball of radius \(\ell\) about the support again has
at most \(50t^4\) vertices. The last join of any offending path must arrive in this fixed ball,
since the suffix of the path uses no join. At most \(100t^4\)
ends belong to vertices in the ball.

Trace a path from one support vertex, specifying a starting end
and thereafter leaving each vertex by its other end. Reveal joins
only as needed. At each fresh query either there is
no partner, or conditional on a match the partner is uniform among
the remaining opposite ends. This holds from either side of an
injection. Each earlier query on a continuing trace found a match, since an
unmatched end stops the trace. At most \(\ell\) pairs have thus been
exposed, so there are at least \(S-\ell\) possible partners
when there is a match. A simple path does not use an already traversed
join again. There are at most \(4t\) starting ends and at most
\(\ell\) possible positions for the last join. Bound each trace
separately, without conditioning on the other traces. The union
bound gives
\[
                   4t\ell\,\frac{100t^4}{S-\ell}\le 1/(3t).
\]

\item \textbf{Long paths.} After fixing all subrounds and matchings,
sample a single
set of rows on this side, including each independently with probability
\(1/t\). Delete them and use this same set in every subround.
Also delete \(R\) if a simple path of length \(\ell\) starts on its
support in \(\Gamma\) with just the sampled rows deleted.

Before deletion there are at most \(4t\) candidate paths. Associate
each edge of a path to a row on which it depends, assigning a join
to its tail row. A row accounts for at most \(t\) edges, since it
supplies either cuts or contacts and at most one outgoing join.
Thus at least \(\ell/t\) distinct rows must all escape sampling
for that path to survive. The extra deletion probability is at most
\[
                     4t(1-1/t)^{\ell/t}\le 1/(3t).
\]
\end{enumerate}

Take the union of these deletions. Each row is deleted with probability
at most \(1/t+3/(3t)=2/t\). Weighting a row by its number of visits
and summing over at most \(2N\) visits on the two sides, we obtain
the following bound for the total number \(b\) of deleted visits.
\begin{equation}\label{eq:delete}
                              \E b\le 4N/t .
\end{equation}

\subhead{Verification of the tests}
Split the initial pieces at every cut of a deleted row. We claim that,
at the beginning of each subround, all surviving original rows of that
subround use disjoint pieces and still work. We will only use joins
within lists of rows, after opening cycles and subdividing lists as
below. Argue inductively. The current paths form a subgraph of
\(\Gamma\) after the deletions, since a completed subround contributes
its surviving contacts and a subset of its joins. The claim about
the subgraph holds initially because we split at every deleted cut.

By test (3), any simple path starting at the support of a surviving
row has length less than \(\ell\). Thus two such rows cannot use the
same piece, by test (1). Now take a projected link in the test of
one row \(R\). It is a path outside the cuts of \(R\), possibly of
length zero. By test (2) it uses no join.

This path cannot meet the support of another row of the same
\emph{original} round. Indeed, up to its first such meeting it could
use only contacts of earlier rounds and cuts of later rounds. Every
edge supplied by another row of this round has both endpoints on
that row's support. The earlier contacts and later cuts were present
throughout the original round. At the earlier of the two original
tests, the cuts of the two rows would therefore have been within
distance \(\ell\), contrary to separation. This also rules out a
meeting at the starting vertex.

Consequently every projected link of \(R\) was present in its original
test. Indeed the path has only edges common to both tests and avoids
the cuts of \(R\), so it connects the same two slots there.
Its bands can only have split. It still works, with at most
four entries on nonsingleton bands. Since the different rows of the
subround use disjoint pieces, we may concatenate them along their joins.
Concatenate their presentations in traversal order. Each new first
visit now joins the last output of its predecessor to its first input.
This proves feasibility and completes the induction.

\subsection{Counting rows and flips}

\subhead{Lists and classes}
After the deletions, open every remaining directed cycle at one join.
Partition each directed path greedily into maximal consecutive blocks
of at most \(t\) visits, keeping the original rows intact. Drop the
joins between successive blocks. Two successive blocks have more
than \(t\) visits in total, so the latter step costs at most \(2N/t\)
joins on each side. Each surviving block now gives one concatenated
row. All blocks of a subround form one class, and there are at most
\(t^{12}K=t^{27}\) classes per side.

If a side starts with \(\lambda_0\) intervals, it has \(h-\lambda_0\)
original rows, since each increases the piece count by one. Deleting
a row removes at most two joins and also removes one row. Opening
cycles and partitioning cost at most \(c+4N/t\) joins over both
sides. Each join left reduces the row count by one. Thus we have at most
\[
       2h-2|\mathcal T|+b+c+4N/t=2D+b+c+4N/t
\]
concatenated rows in total.

\subhead{Cost}
Condition on all choices made up to this point, including the
proposed joins and the deletions. Expand the retained paths.
This preserves the row tests and classes.
Preparing uniform initial arrangements on both sides costs at most
\(3(2\lambda+b)\) flips by the elementary rule of Section~\ref{sec:tilt}.
Apply Proposition~\ref{prop:execute}. The two visit counts total at
most \(2N-|E|-|F|\), and the extra flips have conditional expectation
at most \(15(2D+b+c+4N/t)+2N/t\).

The final stacks have at least
\[
                    |E|+|F|+|\mathcal T|-2b-c-4N/t
\]
common adjacencies. Indeed a deleted row of \(k\) visits loses at
most \(k-1\) contacts and two joins. The common edges form paths. Subtracting this lower bound from \(N\)
gives at most \(D+2b+c+4N/t\) paths. Reorder these paths and undo
the second execution and its preparation.

The conditional expected number of flips beyond \(2N-|E|-|F|\)
is therefore at most
\[
\begin{aligned}
 &\underbrace{3(2\lambda+b)}_{\text{preparation}}
 +\underbrace{15(2D+b+c+4N/t)+2N/t}_{\text{execution}}
 +\underbrace{3(D+2b+c+4N/t)}_{\text{final rearrangement}}\\
 &\hspace{18mm}=6\lambda+24b+18c+33D+74N/t .
\end{aligned}
\]
Taking expectations and using~\eqref{eq:T}, \eqref{eq:cycles}
and~\eqref{eq:delete} bounds this by
\[
       72\lambda+\frac{33}2 \Delta+221N/t
          \le 80\lambda+20\Delta+250N/t .
\]
This proves~\eqref{eq:transfer}. All graph operations take polynomial
time, including the path tests in graphs of maximum degree two.
This completes the proof of Lemma~\ref{lem:joining}.
\hfill\(\square\)

\subhead{Relation to earlier work}
For fixed \(t\) the classes above also meet the hypotheses of
\cite[Proposition 9]{QSW}. That result would suffice for the limit
by taking \(N\) to infinity first and then \(t\) to infinity.
Our proof uses Proposition~\ref{prop:execute}, proved below, to
allow \(t\) to grow with \(N\). At the end of Appendix~\ref{app:execute}
we give a shorter self-contained proof of the limit.

\section{Executing a schedule one row at a time}\label{app:execute}

We prove Proposition~\ref{prop:execute}. Start with the pieces in
uniform random order, with independent fair signs. We choose a row
and change the order so that its visits can be performed. After the
visits we restore uniformity on the new pieces. The key is to do
both rearrangements at constant expected cost per row, apart from
a small allowance per class.

A single prescribed signed order of \(s\) pieces has probability
\(1/(2^s s!)\). For rows of length comparable to \(\log N\), the
factorial would make this probability too small. We first show
that many different orders allow the same row.

\subsection{How often is a row ready?}\label{sec:many}

A row is \emph{ready} in a given order if all its visits succeed
without preparatory flips. If the row uses \(s\) pieces, its
\emph{density} is the fraction of their \(2^s s!\) signed orders
in which it is ready. An entry is isolated if its band has length one.

\begin{lemma}\label{lem:many}
A working row of \(k\) visits with at most four nonisolated entries
has density at least \(2^{-20k}\). Its density can be computed exactly
in polynomial time. Both conclusions hold for a concatenation of
such rows on disjoint pieces, with \(k\) the total number of visits.
\end{lemma}

\begin{proof}
Fix a successful presentation. Number the cuts in visit order and
label the output and input slots of cut \(i\) by \(i\) and \(-i\),
respectively. Call the at most four initially nonisolated entries
\emph{distinguished}, keeping this designation until they are
visited. Between their visits, and before the first and after the
last, there are at most five runs of isolated visits. We will
shorten each run, then count ways to put back the omitted entries.

\subhead{Removing repetitions}
During one run let \(d\) be the number of distinguished entries
still present. At the start and after every visit of the run, record
\begin{itemize}
\item the signed order of those \(d\) entries,
\item which of the \(d+1\) gaps before, between and after them
contain at least one entry.
\end{itemize}
The gaps can also contain isolated entries from later runs. The number
of possible records is at most \(d!\,2^d\,2^{d+1}\).

If a record occurs twice at least two visits apart, omit the visits
between the two occurrences. To justify this, consider the two lists
at these times. In each occupied gap of the earlier list, replace one
entry by the entire corresponding gap of the later list and erase
the other entries in that gap. Make all replacements simultaneously.
The result is exactly the later list, since the distinguished entries
agree and the empty gaps coincide.

We can make these same changes in the \emph{initial} presentation.
Each entry to be replaced or erased was a separate band, and none
was visited before the first occurrence. By~\eqref{eq:projection},
each earlier visit either leaves a substituted string alone or
reverses it and changes every sign. Thus we insert each string
initially in the orientation that gives the desired list at the
first occurrence. All earlier visits still succeed, and the test
can continue from the second occurrence.

Repeat until no such pair remains. Each record now occurs at most
twice in its run. Different runs have different \(d\), so the
shortened presentation has at most
\[
       4+2\sum_{d=0}^4 d!\,2^{2d+1}
       =4+2(2+8+64+768+12288)=26264
\]
entries. Each run has lost either no visits or at least two.

\subhead{Restoring the omitted visits}
Within a run the isolated entries can be relabelled freely. Relabel
the surviving visits in order with the \emph{last} labels of their
original run. The omitted labels now form a group to be visited
just before these survivors. Append the groups to the shortened
presentation in chronological order.

When a group of \(g\ge2\) entries is due, the remaining short list
forms a prefix \(P\) before it. No earlier visit has reached this
group. We want to visit the group in order and leave
\(P\) unchanged. Reserve the last two positions for the last two
visits \(x,y\). Place the other \(g-2\) entries in any order. Each
has a unique initial sign that makes its visit succeed, since
preceding flips depend only on positions. These \(g-2\) visits
leave the prefix equal to \(P\) or \(\rev P\) and do not reach
the reserved positions. Choose their contents according to
\[
\begin{aligned}
     P\,x\,y &\ \xrightarrow{x}\ \rev P\,y
                   \ \xrightarrow{y}\ P,\\
     \rev P\,(-y)\,x &\ \xrightarrow{x}\ y\,P
                   \ \xrightarrow{y}\ P .
\end{aligned}
\]
Thus this group gives at least \((g-2)!\ge g!/3^g\) choices.

If the shortened presentation has \(a\) bands, write \(g_1,\ldots,g_5\)
for the numbers omitted in the runs, using zeros as needed. Each
omitted entry was a separate band, so \(a+\sum_i g_i=s\). There are six groups, so
\(s!/(a!\prod_i g_i!)\le6^s\). Also \(a\le\min(s,26264)\),
\(s\le k\) and \(36\cdot26264<2^{20}\). Hence
\[
  \text{density}
  \ \ge\ \frac{\prod_i(g_i!/3^{g_i})}{2^s s!}
  \ \ge\ \frac{1}{36^s a!}
  \ \ge\ (36\cdot26264)^{-s}
  \ \ge\ 2^{-20k}.
\]

\subhead{Example}
In \((3,7,-5,4,9,1,-8,-6,2)\) let \((9,1)\) be the only band
of length greater than one. Just before visits \(3\) and \(8\)
the lists are
\[
                 (6,8,3,7,-5,4,9)\qquad\text{and}\qquad(8,9).
\]
In both lists the only distinguished entry is \(9\) and only the
gap before it is occupied. Replacing that gap by \(8\) gives the
shortened initial presentation \((9,1,-8,2)\) for visits \(1,2,8,9\).
Relabel \(2\) as \(7\) and append the group for visits \(2,\ldots,6\).
One resulting presentation is \((9,1,-8,7,2,3,4,-6,5)\).

\subhead{Computing the density}
Enumerate the placements and orientations of all nonsingleton bands.
Represent isolated entries by identical stars, unchanged by a flip.
Count completions recursively by~\eqref{eq:projection}. A distinguished
visit requires the specified signed entry. For an isolated visit,
try each star in turn and sum the counts. The empty list contributes
one. Each successful sequence of choices fixes the original positions
of the isolated entries and forces their signs, so it counts one order.

Store counts by visit index and list. At most four signed entries and
five lengths of strings of stars determine the list. There are thus
polynomially many states, each with at most \(k\) choices and count
at most \(2^s s!\), using \(O(s\log(s+1))\) bits. Divide the total by \(2^s s!\).

\subhead{Concatenating rows}
For rows on disjoint pieces, the densities multiply~\cite[Section~6.1]{QSW}.
Fix the positions and signed order of the pieces used by the first row.
This determines whether it succeeds. If so, each visit turns over
a fixed number of the other pieces, starting from the top, since
it ends at a prescribed slot in a piece used by the row. After erasing
the pieces of the first row, the remaining ones have undergone a fixed
signed permutation. Their signed order is therefore still uniform.
Iterating gives the product formula.
\end{proof}

\subsection{Selecting a row}

Among \(j\) pieces fix \(m\ge1\) disjoint sets \(S_i\) of size \(s\),
where \(1\le s\le t\) and \(ms\le j\le N\). For each \(S_i\) prescribe
a family containing a fraction \(p_i>0\) of its \(2^s s!\) signed
orders. We call \(S_i\) \emph{ready} in \(w\) if its induced signed
order belongs to this family. Compare two distributions.
\begin{enumerate}[label=(\roman*)]
\item Choose a uniform signed word on the \(j\) pieces.
\item Choose \(i\) uniformly from \(1,\ldots,m\), then choose a uniform
      signed word conditional on \(S_i\) being ready. Return both.
\end{enumerate}
In (ii), conditional on \(w\), the probability of choosing a ready
set \(S_i\) is proportional to \(1/p_i\). Indeed, for the uniform law \(U\),
\[
        \Pr_{\mathrm{(ii)}}(i,w)
        =\frac{U(w)}{m p_i}\,\ind{S_i\text{ is ready in }w}.
\]

\Needspace{5\baselineskip}
\begin{example}
Take two rows on disjoint pieces. Number each row's outputs in visit order.
With bands \((1),(2)\) the first row is ready in
\((1,2)\) and \((-2,1)\). With bands \((1,3),(2)\) the second is ready
only in \((-2,1,3)\). The densities are \(1/4\) and \(1/8\).
If both are ready, (ii) gives the second row twice the weight of the first.
\end{example}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:select}
Let \(1\le A\le N\) be an integer such that \(p_i\ge1/A\) for every
\(i\). Suppose that membership in each family can be tested and its
density computed in polynomial time. One can pass in either direction
between (i) and (ii) by flipping prefixes of whole pieces. The
expected cost is at most \(15s\) flips, and at most six flips when
\(m\ge m_0=t^{10}A\). The expected running time is polynomial.
\end{lemma}

\begin{proof}
We first give a direct method valid for all \(m\).
Starting in (i), choose \(i\) uniformly. At the positions occupied by
\(S_i\), impose a uniform signed order from its family. Sample the
order by rejection from all signed orders of \(S_i\), using \(1/p_i\le A\)
trials in expectation. In reverse, put a uniform unrestricted signed
order at these positions and forget \(i\). Both directions work
because in a uniform word the relative signed order on \(S_i\) is
independent of its set of positions and of the other pieces. At
most \(s\) exchanges and \(s\) sign corrections cost at most
\((12+3)s\) flips by Section~\ref{sec:tilt}.

\subhead{When many rows are available}
Suppose \(m\ge m_0\). Divide the word into \(B=t^4\) full blocks of
length \(b=\lfloor j/B\rfloor\) and a tail. Call \(S_i\)
\emph{separated} if its pieces lie in distinct full blocks. In (i)
choose an auxiliary uniform \(i\) independently of the word. In
either law, conditional on \(i\), the \emph{unordered} set of
positions of \(S_i\) is a uniform \(s\)-subset. In (ii) only the
relative order and signs on these positions are restricted. Thus
the probability of separation is the same in both directions,
\[
 \theta=\frac{\binom Bs b^s}{\binom js},\qquad
 1-\theta\le\binom{s}{2}\frac1B+\frac{sB}{j}\le\frac1{t^2}.
\]
Indeed, when drawing \(s\) positions without replacement, the chance
that a given pair of draws hits the same full block is at most
\((b-1)/(j-1)\le1/B\). The chance of hitting the tail is at most
\(sB/j\). The last inequality uses \(s\le t\) and \(j\ge ms\).
If \(S_i\) is not separated, use direct sampling for this \(i\).
It preserves the set of positions, so remains valid under this
conditioning.

\subhead{Changing the distribution by rearranging blocks}
Now condition on separation of the chosen \(S_i\), then forget
\(i\). For each word \(w\) put
\[
 \begin{aligned}
 h(w)&=\#\{i:S_i\text{ is separated in }w\},\\
 H(w)&=\sum_{i:\,S_i\text{ is separated and ready in }w}1/p_i .
 \end{aligned}
\]
Summing over \(i\), the two conditional probabilities of \(w\) are
\[
 \frac{U(w)h(w)}{m\theta}\quad\text{in (i)},\qquad
 \frac{U(w)H(w)}{m\theta}\quad\text{in (ii)} .
\]
Under the unconditional uniform law,
\[
             \E(H\mid\text{fiber})=h,\qquad \E H=m\theta .
\]
Indeed, the separated sets are fixed within a fiber. For each such
set the \(s\) blocks containing its pieces occur in a uniform relative
order with independent fair orientations. Its probability of being
ready is therefore \(p_i\).

These conditional word distributions are exactly \(U_h\) and \(U_H\)
of Lemma~\ref{lem:tilt}. Apply that lemma in the required direction
with \(M=mA\). When passing to (ii), recover the index by choosing
among the ready separated sets with weights \(1/p_i\). In reverse
only the word is required.

\subhead{Expected cost}
Under the uniform law fix the unordered positions of every \(S_i\).
Their relative signed orders are then independent. The conditional
mean of \(H\) is \(h\), and its conditional variance is
\[
           \sum_{i:\,S_i\text{ separated}}
                  \frac{p_i(1-p_i)}{p_i^2}
           \le A h .
\]
Taking expectations and using \(\E h=m\theta\) gives
\(\E[(H-h)^2]\le A m\theta\). By~\eqref{eq:tilt},
including the probabilities of both cases, the expected cost is
at most
\[
    15s(1-\theta)+3B\theta\,\frac{\sqrt{A m\theta}}{m\theta}
    \ \le\ \frac{15}{t}+3t^4\sqrt{\frac A m}
    \ \le\ \frac{18}{t}\ \le\ 6 .
\]
Given separation, Lemma~\ref{lem:tilt} uses at most
\(mA/(m\theta)\le 2A\) proposals in expectation. All sums and
ratios have polynomial bit length, even with a common denominator
formed by multiplying the individual denominators. Since \(A\le N\),
the running time is polynomial in expectation.
\end{proof}

\subsection{The order after a row}

Mark the \(s\) pieces used by a fixed working row. Its \(k\) visits
remove \(k\) cuts and add \(k-1\) contacts, replacing these pieces
by \(s+1\) new marked pieces. The cuts and contacts determine the
new paths independently of the order in which the pieces appeared.
All unmarked pieces remain intact.

\begin{lemma}\label{lem:output}
Start with a uniform signed order of the \(j\) pieces conditional on
the row being ready. After the visits the signed order of the
\(j+1\) pieces is uniform subject to two conditions.
\begin{enumerate}[label=(\arabic*)]
\item A particular new marked piece is first in a prescribed orientation.
\item The other \(s\) marked pieces have relative signed order in a
      family of the same density as the readiness family.
\end{enumerate}
Membership in the new family can be tested in polynomial time.
\end{lemma}

\begin{proof}
First erase the unmarked pieces. This commutes with every visit,
since each flip ends at a marked cut. The last output becomes the
top end, so it identifies the first new piece and its orientation.
Perform the visits and omit the first new piece.
This gives an injective map from ready orders to signed orders of
the other \(s\) new pieces. Indeed, put the first piece back and
undo the visits in reverse order. Immediately after a visit, its input slot is just
below the flipped prefix. The slot is known, so it specifies exactly
which prefix to flip back~\cite[Section~6.3]{QSW}. The image family
therefore has the same cardinality and density as the original one.
For a membership test, attempt this inversion, check the recovered
order and replay the visits.

The same inversion proves injectivity with the unmarked pieces
present. For each fixed ready order the number of full input words is
\[
                   \binom js 2^{j-s}(j-s)! .
\]
We choose the \(s\) marked positions, then order and sign the other
pieces. There are exactly as many full output words for each order
in the image family, since the top piece is fixed and \(j\) positions
remain. The injection is thus a bijection onto the stated set, which
proves uniformity.
\end{proof}

We can remove condition (1) with at most three flips. Insert the
top piece at a uniform position \(i\) with an independent fair sign.
Writing \(x\) for that piece and counting flip lengths in pieces,
we have, for \(|P|=i-1\),
\[
           x\,P\,Q\ \xrightarrow{\,f_i\,}\ \rev P\,(-x)\,Q
                    \ \xrightarrow{\,f_{i-1}\,}\ P\,(-x)\,Q .
\]
If needed, turn \(x\) over first, and omit the last flip for \(i=1\).
There are \(2(j+1)\) equally likely choices of position and sign.
They leave the order and orientations of the other pieces unchanged,
so only condition (2) remains.

\Needspace{14\baselineskip}
\subsection{Induction over a class}

\begin{proof}[Proof of Proposition~\ref{prop:execute}]
Subdivide each class according to the number \(s\) of pieces used by
a row. There are now at most \(t\cdot t^{27}\) classes. Their rows
still work, since the rows in an original class use disjoint pieces.
Set \(A=2^{20t}\le N\). For each row the readiness family and the
image family have the same density, at least \(2^{-20t}\), by
Lemmas~\ref{lem:many} and~\ref{lem:output}. Thus we can apply
Lemma~\ref{lem:select} to either family.

\subhead{The induction}
Consider a class of \(q\) rows. After \(i\) rows we maintain two
properties. The completed rows form a uniform \(i\)-subset \(D\) of
the class. Conditional on \(D\), the current pieces have uniform
signed order. The pieces themselves are determined by \(D\), since
the rows act on disjoint pieces. These properties hold initially
by the hypothesis on the starting order.

Apply Lemma~\ref{lem:select} forward to the readiness families of
the \(q-i\) unused rows. This selects a uniform unused row \(R\) and
gives a uniform signed order conditional on \(R\) being ready.
Perform \(R\) and randomize the position and sign of the first
piece. Conditional on \(D,R\), the new order is now uniform subject
only to the image condition for \(R\) in Lemma~\ref{lem:output}.

The key is to condition next \emph{only} on \(D'=D\cup\{R\}\).
For any \((i+1)\)-subset \(S\) and \(r\in S\),
\[
     \Pr(D'=S,\ R=r)
       =\frac{1}{\binom qi(q-i)}
       =\frac{1}{\binom q{i+1}(i+1)} .
\]
Hence \(D'\) is uniform and, given \(D'\), the last row \(R\)
is uniform in \(D'\). For each completed row, its image test concerns
the \(s\) new pieces other than the one that was first after its
visits. These sets are disjoint and remain intact.
Thus the pair consisting of \(R\) and the current word has exactly
law (ii) for the \(i+1\) image families, with only \(R\)'s condition
imposed. Apply Lemma~\ref{lem:select} backwards and forget the last
row. This restores uniformity given \(D'\), as required. At the end
of the class the piece set is fixed and the next class starts with
a uniform signed order.

\subhead{Cost}
The two applications of Lemma~\ref{lem:select} and the insertion
cost at most \(6+6+3=15\) extra flips in expectation per row when
both \(q-i\) and \(i+1\) are at least \(m_0=t^{10}A\). Each of
these two counts is below \(m_0\) at most \(m_0\) times per class.
Allowing another \(15s\le15t\) flips for each such application, the
expected number of extra flips over \(R_0\) rows is at most
\[
   15R_0+(t\cdot t^{27})(2m_0)(15t)
     =15R_0+30t^{29}m_0
     \le 15R_0+N/t .
\]
Indeed, \(30t^{30}m_0=30t^{40}2^{20t}\le 2^{128t}\le N\) by
\eqref{eq:size}. Each extra flip ends between pieces or at the
bottom. The expected running time is polynomial.
\end{proof}

\Needspace{14\baselineskip}
\subhead{A shorter proof of the limit}
To prove just \(G(n)/n\to3/2\), we can omit Lemma~\ref{lem:many}.
For each row allow only one working order, obtained by concatenating
the given presentations of its constituents. Lemma~\ref{lem:output}
still holds, since its inversion and counting argument works for
any nonempty subfamily of the ready orders. The density is now
\(1/(2^s s!)\ge1/(2^t t!)\). Use
\[
     A=2^t t!,\qquad m_0=t^{10}A,\qquad
     t=\left\lfloor\frac{\log_2 N}{128\log_2\log_2 N}\right\rfloor .
\]
For large \(N\) this satisfies~\eqref{eq:size} and
\(\log_2 A\le t(1+\log_2 t)\le(\log_2 N)/64\), so
\(30t^{30}m_0\le30t^{40}N^{1/64}\le N\). The preceding argument
and~\eqref{eq:rate} now give
\[
                 G(n)\le \tfrac32 n+
                 O\!\left(\frac{n\log\log n}{\log n}\right).
\]

\clearpage
\section{Two lower bounds by counting neighbors}\label{app:lower}

Read flip sequences from left to right. For \(S=(s_1,\ldots,s_n)\), negation gives
\(-S=(-s_1,\ldots,-s_n)\). The \emph{full flip} \(f_n(S)=\rev S\)
also reverses the order.
Put \(L_n=\lceil 3n/2\rceil+1\). A single flip links the two bounds,
\[
          -I_n=(-1,-2,\ldots,-n)\ \xrightarrow{\,f_1\,}\
                    J_n=(1,-2,\ldots,-n).
\]
We prove Cibulka's bound~\cite[Theorem~1]{C} for \(-I_n\) and show
that when \(n\ge3\), equality rules out \(f_1\). For a related
restriction on the flips sorting \(-I_n\) in \(L_n\) steps when \(n\)
is even, see J\"ager and Oijid~\cite[Lemma~5]{JO}.

\begin{proposition}\label{prop:negation}
For \(n\ge2\), every sequence sorting \(-I_n\) has length \(k\ge L_n\).
Suppose \(n\ge3\), \(2k\le3n+4\), and the sequence uses \(f_1\).
Then \(2k=3n+4\). There are exactly two flips of length one, one on
each of two pancakes that remain consecutive throughout the sequence.
\end{proposition}

\begin{proof}
A sequence sorting \(-I_n\) sends every stack \(S\) to \(-S\), by signed
relabelling. Negation commutes with every flip, so every cyclic shift
of the sequence has the same effect~\cite[Section~5]{CB}. Repeat the
sequence periodically. Starting at any time, after one period each
pancake returns to the same position with its sign reversed. In particular
the unsigned motion repeats. A period contains at least two full flips.
With none the bottom sign could not change, and with just one the
bottom label would change.

\subhead{Two exclusions}
We prove the lower bound by induction. For \(n=2\) a shortest sequence
has no equal consecutive flips even cyclically. Separating the two
required full flips therefore takes at least two other flips.
Let \(n\ge3\) and consider any sequence with \(2k\le3n+4\), since
longer ones already satisfy the bound. Cancel equal consecutive flips
cyclically until none remain. The reduced sequence still negates every
stack and has length \(4\le m\le k\) by the same full-flip argument.

The reduced sequence cannot contain \(f_h f_1 f_h\) cyclically for
\(h\ge2\). Otherwise rotate to start there and apply it to \(-I_n\).
Delete pancake \(h\) throughout the route. This erases the middle
flip and makes the other two copies of \(f_{h-1}\), which cancel.
Each later flip projects to a flip or the identity. Renumbering the
remaining pancakes gives a sequence sorting \(-I_{n-1}\) in at most
\(m-3\) flips. By induction,
\[
         m-3\ge L_{n-1},\qquad
         2m\ge 2(L_{n-1}+3)\ge 3n+5>2k,
\]
contrary to \(m\le k\).

\subhead{Counting changes}
At each flip count the last pancake of the prefix. For a flip of
length at least two also count the object just below the cut, using
a fixed plate below the bottom pancake. If \(s\) flips have length one,
the total count is \(2m-s\). The plate is counted at least twice.
Each object's count is independent of where we start the period,
since the unsigned motion repeats.

Fix a pancake \(p\). Start the period with \(p\) off the top, possible
since there is a full flip. Whenever \(p\) is off the top, record the
unsigned neighbors touching its two physical faces, in fixed face
order. They are distinct. After a period they have exchanged
places in this record, since \(p\) has turned over. A cut just above
\(p\) can change only its upper neighbor and leaves it unchanged for
\(f_1\). All flips keeping \(p\) off the top and away from the cut
preserve both neighbors.

Group each visit of \(p\) to the top into one event. It enters by
\(f_\ell\) and leaves by \(f_j\), with \(\ell,j\ge2\). There is at most
one intervening \(f_1\). We count \(p\) at entry and at the intervening
\(f_1\), if present. Let \(q,a\) be the neighbors above and below \(p\)
just before entry, and let \(b\) be the object below the departure cut.
Listing first the face that initially touched \(q\), we obtain
\[
\begin{array}{@{}lcc@{}}
 \text{Visit} & \text{Neighbors before and after} & \text{Count for }p\\[2pt]
 f_\ell f_j       & (q,a)\longmapsto(q,b) & 1\\
 f_\ell f_1 f_j   & (q,a)\longmapsto(b,q) & 2 .
\end{array}
\]
Indeed \(q\) stays just below \(p\) during the visit, and \(f_1\)
changes which face of \(p\) touches it. Also \(a\ne b\). The object
\(a\) stays at position \(\ell+1\) until departure, so equality
would force \(j=\ell\), excluded in both rows. This includes the
case where either object is the plate.

To exchange two distinct neighbors by changing one at a time takes
at least three changes. With only two, the intermediate pair would
have a repetition. A single visit of count two cannot exchange them
either, since \(a\ne b\).
Thus each pancake is counted at least three times, giving
\begin{equation}\label{eq:neighborcount}
                       2m-s\ge3n+2 .
\end{equation}
This gives \(k\ge m\ge\lceil(3n+2)/2\rceil=L_n\).
In fact \(m=k\), since one cancellation would give
\(2m\le2k-4\le3n\).

\subhead{When a flip of length one occurs}
Suppose \(s>0\). Subtract the plate's contribution and the three
counts required for each pancake. The total excess is at most
\[
                   (2k-s)-2-3n\le 2-s .
\]
Fix an \(f_1\) on \(p\) with \(q\) below it. Then \(p\) has count at
most four. Two visits of count two would give \(s\ge2\), leaving
no excess, yet \(p\) alone would use one extra count.

Start the period just before this visit. It takes \((q,a)\) to
\((b,q)\), and the period must end at \((a,q)\). At most two changes
of one neighbor remain, and one is needed to replace \(b\) by \(a\).
The second face therefore cannot lose and regain \(q\) in the record.
Nor can \(q\) detach temporarily during a later visit to the top.
In the first row of the table the unchanged neighbor stays attached
throughout, and the other neighbor changes. Thus \(p,q\) stay
consecutive for the entire period.

Every flip containing both reverses their order. There must be an
even number of such flips, since their order returns. To reverse
the sign of \(q\), some flip must therefore contain \(q\) but omit
\(p\). A prefix ending at \(q\) with \(p\) just below would separate
them unless its length were one. Thus there is also an
\(f_1\) on \(q\). Now \(s\ge2\), so~\eqref{eq:neighborcount} and
\(2k\le3n+4\) force \(s=2\) and \(2k=3n+4\).
\end{proof}

\begin{proof}[Lower bound for \(J_n\) in Theorem~\ref{thm:main}]
For \(n\ge3\), prepend \(f_1\) to a sorting sequence for \(J_n\).
The resulting sequence sorts \(-I_n\) and contains \(f_1\).
Since \(2L_n\le3n+3\), Proposition~\ref{prop:negation} gives
\(1+d(J_n,I_n)>L_n\) upon taking a shortest sequence for \(J_n\).
Integrality gives \(d(J_n,I_n)\ge L_n\).
For \(n=2\) the sequence \(f_2 f_1 f_2\) sorts \(J_2\) in three flips.
\end{proof}

\begin{corollary}\label{cor:even}
For even \(n\ge4\), \(d(J_n,I_n)=L_n\) if and only if some sorting
sequence of length \(L_{n-1}\) for \(J_{n-1}\) has \(-1\) on top at
an intermediate step.
\end{corollary}

\begin{proof}
If \(d(J_n,I_n)=L_n\), prepend \(f_1\) to a shortest sorting sequence.
Since \(2(L_n+1)=3n+4\), Proposition~\ref{prop:negation} implies that
pancakes \(1,2\) remain consecutive and that the only other \(f_1\)
acts on pancake \(2\).
In the original route from \(J_n\), encode the pair by \(+1\) in
its original order and \(-1\) in the opposite order, ignoring its
signs. Decrease the other absolute labels by one. Omit the flip of
pancake \(2\) alone. Every other flip acts on whole items, reversing
the order of the pair whenever it contains it. This sorts \(J_{n-1}\)
in \(L_n-1=L_{n-1}\) flips. At the omitted flip pancake \(2\) is
above pancake \(1\), so the encoded top is \(-1\).

Conversely expand the first item of \(J_{n-1}\) to \((1,-2)\),
increasing the other absolute labels by one. Lift each flip by increasing its
length by one exactly when its prefix contains the expanded item.
When \(-1\) is first on top, insert one flip,
\[
                  (2,-1,\ldots)\ \xrightarrow{\,f_1\,}\
                                       (-2,-1,\ldots).
\]
The pair now represents the signed block
\((1,2)\) in reversed orientation, so the remaining lifted flips
finish the sort in a total of \(L_{n-1}+1=L_n\) flips.
\end{proof}

\Needspace{13\baselineskip}
\section*{Use of artificial intelligence}
OpenAI Codex assisted substantially in developing the mathematical
arguments, writing and running verification programs, reviewing the
proofs and drafting the manuscript. The proofs are self-contained
and require no computational verification.

\end{document}